\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,nohead,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[hidelinks,
 pdftitle={Finite local balance, a linear Oler remainder and the strong sausage conjecture in three dimensions},
 pdfauthor={Zihan Liu},
 pdfsubject={Conditional arguments for independent review}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\vol}{\operatorname{vol}}\newcommand{\dist}{\operatorname{dist}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\sph}{\mathbb S^2}\newcommand{\Star}{r_*}
\newcommand{\dd}{\,d}\newcommand{\cost}{\mathcal Q}
\newcommand{\area}{\mathcal A}\newcommand{\per}{\mathcal P}
\newcommand{\capo}{a_{\circ}}\newcommand{\Nn}{\mathcal N}\newcommand{\targ}{p_n}
\newcommand{\HH}{\mathcal H^2}\newcommand{\res}{\!\restriction\!}
\newcommand{\spt}{\operatorname{supp}}\newcommand{\conv}{\operatorname{conv}}

\newcommand{\Dh}{\widehat\Delta}\newcommand{\Mh}{\widehat{\mathcal M}}
\newcommand{\Bt}{\mathsf B}\newcommand{\Ft}{\mathsf F}\newcommand{\Tt}{\mathsf T}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{Finite Local Balance, an Optimal Linear Oler Remainder and the Strong Sausage Conjecture in Three Dimensions}
\author{Zihan Liu\\Capital Normal University}
\date{20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We develop a unified approach to two fundamental problems in
three-dimensional sphere packing using the finite local balance
introduced in our earlier work \cite{Liu}. We improve the remainder in the
sharp Oler inequality for arbitrary convex bodies from
$O_K(t^{\frac{5}{3}})$ to $O_K(t)$ and show that the linear
order is optimal. We further give a computer-assisted proof
of the three-dimensional strong sausage conjecture for all
$n\geq 1$ and all positive parameters.
\end{abstract}

\section{Two questions about the boundary}\label{intro}
A finite set is \emph{unit separated} if all distances between distinct points are at least one. Write $B$ for the closed unit ball in $\R^3$, $V$ for volume, and $S$ for surface area. Oler's inequality \cite{OlerA,Oler,FG} gives the planar bound $\frac{2}{\sqrt3}A+\frac{1}{2}P+1$ in a convex region of area $A$ and perimeter $P$. Our first question asks for the correct order of the error after the two highest powers of the dilation in dimension three. Our second question asks for a uniform bound attained by every straight chain of consecutive unit steps.

\begin{theorem}[Linear remainder]\label{linearTh}
For $0<r_-<r_+$ there is a constant $C=C(r_-,r_+)$ such that if $r_-B\subset K\subset r_+B$ up to translation, $K$ is convex and compact, and $t\ge1$, then
\begin{equation}\label{linmain}
 N_K(t):=\max_{\substack{X\subset tK\\X\ {\rm unit\ separated}}}\#X
 \ \le\ \sqrt2\,V(K)t^3+\frac{1}{\sqrt3}S(K)t^2+Ct .
\end{equation}
\end{theorem}
The sites themselves may be on the boundary. Asymptotic counts in a fixed lattice depend on exposed faces and planar covolumes \cite{Betke}. Here the entire configuration may change with $t$.

\begin{theorem}[Strong sausage bound in dimension three]\label{mainth}
Let $X$ be unit separated with $n\ge1$ sites and $K=\conv X$. For every $r>0$ put
\[
 W(r)=V(K+rB),\qquad L_n(r)=\pi r^2\left(n-1+\frac{4r}{3}\right).
\]
Then
\begin{equation}\label{goal}
 W(r)\ge L_n(r)\qquad\text{or}\qquad W(r)>\frac{n}{\sqrt2} .
\end{equation}
In particular the sausage and critical parameters coincide at
$\rho_s(B^3)=\rho_c(B^3)=\sqrt{\frac{2\sqrt2}{\pi}}$.
\end{theorem}

This is the formulation of Betke, Henk and Wills \cite{BHW} given in \cite[Conjecture 3.5]{HW}. For balls of radius $\frac12$ the parameter there is $2r$, the numerator in the density is $\frac{n\pi}{6}$, and a chain of consecutive unit steps has denominator $L_n(r)$. The Kepler fraction is $\frac{\pi}{\sqrt{18}}$. A volume minimizer exists for fixed $n,r$ since the parallel body of a diameter segment bounds the diameter in a minimizing sequence. Applying \eqref{goal} to a minimizer gives the claimed alternative including its strict inequality.

Using classical results of Rogers and Oler, Betke, Henk and Wills \cite{BHW} proved that the sausage and critical parameters coincide for centrally symmetric planar convex bodies. For the disk, the formula in \cite[Theorem 4.1]{HW} gives
\[
 \rho_s(B^2)=\rho_c(B^2)=\frac{\sqrt3}{2}.
\]
In dimension three, Arhelger, Betke and B\"or\"oczky \cite{ABB} proved the corresponding equality for lattice packings of balls,
\[
 \rho_s^*(B^3)=\rho_c^*(B^3),
\]
where the stars denote the restriction to lattice packings. See also \cite[Theorem 7.5]{HW}. Theorem~\ref{mainth} addresses the full finite strong sausage conjecture in dimension three for every $n\ge1$ and every $r>0$, without any lattice assumption.

\subsection{The role of the finite local balance}
Throughout the remainder of the paper, we write
\[
 \rho=\sqrt2,\qquad \sigma=\frac{2}{\sqrt3},\qquad R=\frac{1}{\sqrt2}.
\]
Here $\rho$ and $\sigma$ are the optimal number densities of unit-separated sets in three and two dimensions, respectively, and $R$ is the truncation radius used in our finite cell decomposition. The value of $\rho$ follows from the Kepler theorem \cite{Kepler,Formal}.

In our earlier preprint \cite[Theorems 1.1 and 1.2]{Liu}, we proposed the surface coefficient $\frac{1}{\sqrt3}$ with remainder $O_K(t^{\frac53})$ for general bodies and $O_K(t)$ for polytopes. For Bezdek's strong Kepler problem \cite{Bezdek}, we also proposed the bound
\[
 \frac{\pi}{\sqrt{18}}-\delta_{\rm occ}>
 \frac{\pi}{\sqrt{18}\,(500N^{\frac13}+1)}
\]
for the occupied fraction of $N\ge2$ congruent balls inside a ball. The same local loss at an exposed patch measures a surface correction in the first problem and a strict density deficit in the second. 

Theorem~\ref{linearTh} addresses the first question at the end of \cite[Section 10]{Liu}. Theorem~\ref{mainth} concerns the parallel body of an arbitrary hull. In particular a container need not be round and need not be fixed as $n$ grows.

The key to our approach is that we can preserve a single truncated Voronoi face when constructing a saturated packing around a chosen edge. This makes a \emph{whole} critical-edge cluster available at a finite boundary. The resulting balance retains both the locations of the losses and the cancellation of its signed terms. If one sums the balance over all space at once, one loses the signed information needed for Theorem~\ref{linearTh}. If one keeps only its three most immediate nonnegative terms, one loses the short-edge contributions needed for equality on chains in Theorem~\ref{mainth}. Section~\ref{cells} gives both versions explicitly.

\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.28\linewidth}p{.33\linewidth}p{.32\linewidth}@{}}
\hline
\textbf{Source in \cite{Liu}}&\textbf{Information retained}&\textbf{Use here}\\\hline
\S\S8--10, Lemmas 9.1--9.2&Finite cells and complete clusters&Both theorems, Appendix~\ref{transfer}\\
Proposition 2.1, (10.1)--(10.3)&Local marked measures&Chamber sums and folding\\
Lemmas 3.1, 5.1, (4.5)&Compensation and polygon weights&Counting shallow sites\\
Lemma 6.1&Mean support-plane deviation&Summable reflection error\\
(8.1)--(8.4)&Individual noncritical scores&Short sectors and spherical flux\\\hline
\end{tabular}
\end{center}

\lead{Sharpness and the difference between the two bounds.}
For a regular tetrahedron $K=\conv\{0,v_1,v_2,v_3\}$ of edge one, take $v_i\cdot v_j=\frac12$ for $i\ne j$. Integer combinations with nonnegative coefficients summing to at most $m$ lie in $mK$. A nonzero lattice difference has squared length
$\frac12(\sum k_i^2+(\sum k_i)^2)\ge1$ by parity. As in \cite[Example 1.3]{Liu},
\[
 N_K(m)\ge\binom{m+3}{3}
 =\frac{m^3}{6}+m^2+\frac{11m}{6}+1
 =\rho V(K)m^3+\frac{S(K)}{\sqrt3}m^2+\frac{11m}{6}+1 .
\]
Thus the order in Theorem~\ref{linearTh} cannot be reduced in general. In contrast, Theorem~\ref{mainth} will give the following finite Oler inequality at $\Star=\frac{1}{\sqrt{\pi\rho}}$,
\begin{equation}\label{finiteO}
 n\le\sqrt2\,V(K)+\frac{2^{\frac14}}{\sqrt\pi}S(K)+V_1(K)+1.
\end{equation}
The Steiner convention for $V_1$ and for lower-dimensional $K$ is given in Section~\ref{thresh}. The surface coefficient in \eqref{finiteO} exceeds $\frac1{\sqrt3}$. The benefit is an explicit mean-width term and exact equality on every straight unit chain.

\lead{Reading guide and scope.}
Sections~\ref{chambers}--\ref{cancel} prove Theorem~\ref{linearTh}. Sections~\ref{thresh}--\ref{cert} start again from Section~\ref{cells} and prove Theorem~\ref{mainth}. Neither theorem uses the other. The arguments are proposed implications. We take Hales's packing estimates as external results, give the finite transfer argument from \cite{Liu} in the appendix and cite the additional estimates needed in the first application. The accompanying arithmetic checks do not establish these external results or verify the geometric reductions.

\section{The finite local balance}\label{cells}
Let $\lambda$ be Lebesgue measure, $\HH$ surface measure, and $\mu_Y=\sum_{v\in Y}\delta_v$ for a finite unit-separated set $Y$. We use $B_s(x)$ for an open ball. A restriction of measure is written $\lambda\res E$. Put
\begin{gather*}
 U_Y=Y+RB,\qquad f(l)=\frac{(1.26-l)_+}{.26}\quad(l\ge1),\\
 m_v=\sum_{w\in Y\setminus\{v\}} f(|v-w|),\qquad \kappa_Y(v)=12-m_v,\\
 \omega_0=3\arccos\frac13-\pi,\quad b=\frac{6\omega_0-\pi}{3(4\pi-20\omega_0)},\quad
 A_0=1+12b,\quad \tau=\frac{1}{R^2}\left(\frac{\rho R^3}{3}-\frac{A_0}{4\pi}\right).
\end{gather*}
All terminating decimals are rational. We have $b>.03594$ and $\tau>.1055$. Hales's weighted kissing bound \cite[(6.96)]{Hales} gives $\kappa_Y\ge0$ by saturation and deletion of nonnegative terms.

\subsection{Cells and scores}
We use the finite version of the Marchal decomposition \cite{Hales,Marchal} developed in \cite[Section 8]{Liu}. Truncate the Voronoi region of $v$ at distance $R$ and cone its boundary from $v$. The exposed spherical patches give one-center cones. For a pair $e=\{v,w\}$ of length $l<2R$, the common face
\[
 F_e=\{x: |x-v|=|x-w|\le R,\quad |x-v|\le |x-q|\text{ for all }q\in Y\}
\]
is a disk clipped by half-planes. Join its boundary to the midpoint of $e$. Circular arcs give two-center sectors after coning to both endpoints. Split each straight side at the circumcenter of its triple. The pieces group into three- and four-center cells as described in Appendix~\ref{transfer}. Use maximal connected arcs, allowing a complete circle. The sector formulas are additive in angular width.

For a cell $C$ denote its center labels by $V_C$, its solid angles by $\Omega_{Cv}$ and its interior dihedral angles by $\vartheta_{Ce}$. Write $E_C=\binom{V_C}{2}$. Following \cite[(8.1), (10.1)]{Liu}, we define the signed measure and score by
\begin{equation}\label{PC}
 P_C=\frac{A_0}{4\pi}\sum_{v\in V_C}\Omega_{Cv}\delta_v
 -\frac b{2\pi}\sum_{\{v,w\}\in E_C}\vartheta_{C,\{v,w\}} f(|v-w|)(\delta_v+\delta_w)
 -\rho\lambda\res C,\qquad \gamma_C=-P_C(1).
\end{equation}
Here $\nu(g)=\int g\,d\nu$. Call an edge critical if its length lies in $[h_-,1.3254]$ with $h_-$ as in \cite[Definition 6.88]{Hales}, so $1.231\le h_-\le1.232$. Let $k_C$ count these edges in $C$. The finite input of \cite[Lemmas 8.1 and 9.2]{Liu} reads
\begin{equation}\label{clusters}
 k_C=0\ \Longrightarrow\ \gamma_C\ge0,\qquad
 \Gamma_e:=\sum_{C:e\in E_C}\left(\frac{\gamma_C}{k_C}+\beta_{eC}\right)\ge0
 \quad(e\text{ critical}).
\end{equation}
The corrections sum to zero in each cell. Their precise role is given in Appendix~\ref{transfer}. In particular an individual score in a critical cluster can have either sign.

\begin{prop}[Two forms of the finite balance]\label{balance}
The scalar identity and its marked version are
\begin{align}
 \rho V(U_Y)&=\#Y+b\sum_{v\in Y}\kappa_Y(v)+\sum_C\gamma_C,\label{scalar}\\
 \mu_Y-\rho\lambda+\Delta_Y&=\sum_{\nu\in\mathcal M_Y}\nu,
 \qquad \nu(1)=0,\label{marked}\\
 \Delta_Y&\ge b\sum_{v\in Y}\kappa_Y(v)\delta_v+\rho\lambda\res U_Y^c
      +\tau\HH\res\partial U_Y.\label{positive}
\end{align}
The last two statements are on bounded Borel sets. All three terms on the right of \eqref{positive} can be used simultaneously. Each signed term has a mark $c_\nu$. Its total variation, support radius about that mark, the number of marks per unit ball and the radius needed to determine terms locally are absolutely bounded. The construction commutes with all isometries.
\end{prop}
\begin{proof}
The angles sum to $4\pi$ at a center and $2\pi$ around every edge of length below $2R$. Consequently
$\sum_C P_C=\mu_Y+b\sum_v\kappa_Y(v)\delta_v-\rho\lambda\res U_Y$.
Taking mass gives \eqref{scalar}. To obtain \eqref{marked}, let $c_C$ be the mean of the labels and $c_e$ the edge midpoint. Use the following terms from \cite[(10.1)--(10.3)]{Liu}.
\begin{itemize}
\item On a one-center cone with exposed patch $A$ use $P_C+\tau\HH\res A$ marked at its apex. The volume and solid angle are $\frac{R}{3}|A|$ and $\frac{|A|}{R^2}$. This rule works separately on every measurable subpatch.
\item For each remaining cell with $k_C=0$ use $P_C+\gamma_C\delta_{c_C}$ marked at $c_C$.
\item For a critical edge $e$ use the term marked at $c_e$ given by
\[
 \sum_{C:e\in E_C}\left(\frac{P_C}{k_C}-\beta_{eC}\delta_{c_C}\right)
       +\Gamma_e\delta_{c_e}.
\]
\end{itemize}
Each term has zero mass. The shared location $c_C$ ensures that the corrections cancel as measures. The unused part of \eqref{positive} consists precisely of the nonnegative score and cluster atoms in the last two rules. The construction uses bounded neighborhoods because each truncated region depends only on sites within $2R$. Separation bounds the numbers of sites, constraints, pieces and clusters there. This proves the asserted bounds and equivariance.
\end{proof}

\lead{A consequence used in the second application.}
In \eqref{scalar} one may keep all one-center scores and all two-center scores with $l\le1.10$, dropping the remaining sum for a lower bound. These chosen scores have $k_C=0$. The remaining sum is nonnegative by \eqref{clusters} because it contains every critical cluster intact.

\section{Reflection and continuous chamber sums}\label{chambers}
\lead{First application.}
Set $D=tK$ and let $X\subset D$ be unit separated. When we reflect across a supporting plane, we omit the reflected copies of shallow sites. We compensate for these omissions using \eqref{positive}. Our goal is to use many supporting planes without accumulating an error along the rim of each window. To compare the signed terms for nearby planes we first change their grouping. The estimates to keep in mind are
\begin{align*}
 2(\#X-\rho V(D))&\le\sigma S(D)+\Ft-.04(\Bt+\Tt)+C_Lt,\\
 |\Ft|&\le\frac{C_*}{L}(\Bt+\Tt)+C_Lt .
\end{align*}
Here $\Bt$ records boundary defects, $\Tt$ is the total tested loss in the folded balances, and $\Ft$ is the signed sum. These quantities are defined in \eqref{beta} and Section~\ref{cancel}. The factor $\frac1L$ in the second line will multiply the defects, so we can choose one large fixed window scale $L$.

\subsection{Compensation for omitted copies}
Let a closed half-space containing $X$ have inward height $z$ and boundary reflection $T$. Set
\[
 P=\{p\in X:z(p)<\frac12\},\qquad G=X\setminus P,\qquad Y=X\cup TG .
\]
The reflected set is unit separated since $|p-Tq|^2=|p-q|^2+4z(p)z(q)$ and $|q-Tq|\ge1$ for $q\in G$. For $0\le s\le\frac12$ we use the weights from \cite[Section 4]{Liu}
\begin{align}
 c(s)&=\sqrt{1-s^2},\qquad r(s)=2c(s)-1,\qquad \omega(s)=c(s)(1-c(s)),\notag\\
 W(s)&=r(s)^2-.004\min\left\{1,\frac{(s-.391)_+}{.009}\right\},\qquad
 A(s)=1-W(s)+.10s .\label{weights}
\end{align}
The notation $W(s)$ is local to this first application. In particular $W(0)=1$ and $A$ increases.

\begin{lemma}[Simultaneous allocation]\label{alloc}
There are nonnegative measures $\xi_p$ for $p\in P$ satisfying
\[
 \sum_{p\in P}\xi_p\le\Delta_Y,\qquad
 \xi_p(1)\ge A(z(p)),\qquad \spt\xi_p\subset\overline B_3(p).
\]
\end{lemma}
\begin{proof}
With $D_p=B_{\frac12}(Tp)$ take
\begin{align*}
 \xi_p={}&b\kappa_Y(p)\delta_p
   +b\sum_{q\in G}\big(f(|p-q|)-f(|p-Tq|)\big)\delta_{Tq}\\
 &+\rho\lambda\res(D_p\setminus U_Y)+\tau\HH\res(D_p\cap\partial U_Y).
\end{align*}
Each difference is nonnegative. At $Tq$ the sum of the differences over $p$ is $\kappa_Y(Tq)-\kappa_Y(q)$ by reflection symmetry on $G\cup TG$. The $D_p$ are disjoint. This is the allocation of \cite[Lemma 3.1]{Liu}. Its mass bound is exactly the pointwise compensation estimate \cite[Lemma 5.1]{Liu}, which we take as input. Finally a nonzero difference requires $|p-q|<1.26$, hence $|p-Tq|\le2z(p)+|p-q|<3$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.12cm,y=1.12cm,>=stealth]
 \begin{scope}
 \clip (-3.1,0) -- plot[domain=-3.1:3.1,samples=60](\x,{.047*\x*\x}) -- (3.1,0) --cycle;
 \foreach \u in {-3.6,-3.5,...,3.1}{\draw[thin] (\u,0)--++(.55,.55);}
 \end{scope}
 \draw[very thick,black] plot[domain=-3.1:3.1,samples=40](\x,{.047*\x*\x});
 \draw[black] (-3.1,0)--(3.1,0) node[right] {$\Pi$};
 \draw[black,dashed] (-3.1,.5)--(3.1,.5) node[right] {$z=\frac12$};
 \draw[black,dotted] (-1.45,.31)--(-1.45,-.31);
 \draw[black,->] (1.1,1.25)--(1.1,-1.2);
 \draw[black] (-1.45,-.31) circle (.5);
 \fill[black] (-1.45,.31)circle(1.8pt) node[right]{$p$};
 \draw[thick,black,fill=white] (-1.45,-.31)circle(1.8pt) node[right]{$Tp$};
 \fill[black] (1.1,1.25)circle(1.8pt)node[right]{$q$};
 \fill[black] (1.1,-1.25)circle(1.8pt)node[right]{$Tq$};
 \node at (-2.35,1.27) {$D$};
 \node[anchor=west,text width=5.9cm,align=left] at (4,.12) {\small The omitted point $Tp$ locates a ball of radius $\frac12$ for the allocation. The two copies of $q$ receive equal weight under folding. The hatched gap below the graph contributes a volume error.};
\end{tikzpicture}
\caption{Reflection at a support plane. The open circle is not a site of $Y$.}\label{figfold}
\end{figure}

\subsection{Regrouping across a change of subdivision}
An octahedral hole in a close packing has radius exactly $R$. Its inner cells can change when the vertices move. We use only its outer faces and sum over everything inside.

Fix $\delta=10^{-3}$. A \emph{wall} is a closed triangle of sites with all edges in $[1,1+\delta]$. Let $\mathcal W(Y)$ be their union. Every wall is acute with circumradius at most $\frac{1+\delta}{\sqrt3}<R$, using its largest angle. By the barycentric argument in Appendix~\ref{transfer}, on each side of its circumcenter there is a positive interval of the common Voronoi line before truncation. The six cones from the subdivision fill the pyramid from the wall to the corresponding endpoint. It is a three-center cell or the part of a four-center cell above this face. In the latter case the opposite vertex lies on that same side. Thus no open cell interior crosses a wall. A path crossing only an edge or vertex can be perturbed off the one-dimensional skeleton inside the open cell. For a one-center cone assign directions separately according to the component entered by the open radial segment. Directions along a wall at the apex form a null set.

Call the closure $Q$ of a bounded component of $\R^3\setminus\mathcal W(Y)$ a \emph{chamber} if it is a convex tetrahedron or a convex combinatorial octahedron, has walls as faces, has exactly its vertices $V_Q$ as sites in $Q$, and has no wall in its interior. After an isometry each vertex must be within $\delta$ of its partner in the regular model of edge one. These conditions are local. Enumerate lists of diameter below two, check supporting faces, and test for sites or walls in the interior. Every wall meeting $Q$ has all its vertices within $1+\delta$ of $Q$.

For its genuine polyhedral edges $E_Q$ and vertex mean $b_Q$ put
\begin{equation}\label{alphaQ}
 \alpha_v(Q)=\frac{A_0}{4\pi}\Omega_{Qv}-
 \frac b{2\pi}\sum_{\substack{e\in E_Q\\v\in e}}\vartheta_{Qe}f(|e|),
 \qquad m_Q=\rho V(Q)-\sum_{v\in V_Q}\alpha_v(Q).
\end{equation}

\begin{prop}[One signed term per chamber]\label{relocate}
The balance can be replaced by
\begin{equation}\label{newbal}
 \mu_Y-\rho\lambda+\Dh_Y=\sum_{\nu\in\Mh_Y}\nu,\qquad
 \Dh_Y\ge b\sum_{v\in Y}\kappa_Y(v)\delta_v,\qquad \nu(1)=0 .
\end{equation}
The locality, variation and equivariance assertions persist, with an absolute radius $a\ge10$ for locality and support. Each chamber contributes the single term
\begin{equation}\label{Q}
 \widehat\nu_Q=\sum_{v\in V_Q}\alpha_v(Q)\delta_v-\rho\lambda\res Q+m_Q\delta_{b_Q},
 \qquad m_Q\ge0,
\end{equation}
marked at $b_Q$. Lemma~\ref{alloc} holds for $\Dh_Y$ with support radius five.
\end{prop}
\begin{proof}
Every cell piece inside $Q$ has its center labels in the closure of the piece, hence in $V_Q$. Connected two-center sectors have this property, and exposed patches have been split by direction. Distances between distinct labels are within $2\delta$ of $1$ or $\sqrt2$. Both ranges miss the critical interval. Diagonals of the octahedron have weight zero. Consequently the selected pieces contain no part of any critical cluster.

Near a vertex $U_Y$ contains a full neighborhood, so summing the interior solid angles gives $\Omega_{Qv}$. At the midpoint of a true edge of length $2s$, other sites have distance at least $\sqrt{1-s^2}>s$. The sectors about this midpoint fill the interior wedge and sum to $\vartheta_{Qe}$. Thus the selected signed terms add to
\[
 \sum_{v\in V_Q}\alpha_v(Q)\delta_v-\rho\lambda\res(Q\cap U_Y)+R_Q,
\]
where $R_Q$ consists of their noncritical score atoms and exposed patch measures. Put $M_Q=R_Q+\rho\lambda\res(Q\setminus U_Y)$. This measure is nonnegative and has mass $m_Q$ by the zero-mass identity. Replace $M_Q$ in the loss by $m_Q\delta_{b_Q}$ and make the identical change in the signed sum. This gives \eqref{Q}. The volume pieces are disjoint up to null sets, each patch is split only once, and all atomic contributions are counted with their source labels. The kissing atoms are untouched.

Every moved point travels less than two. For the allocations, use their densities with respect to $\Delta_Y$ on each labeled summand and push them forward by the same maps. Their sum remains dominated by the modified loss and their masses agree with the original ones. Recombine any unused subpatches at their original mark. The local tests and separation give all asserted uniform bounds.
\end{proof}

\subsection{Stability near close-packed layers}
Put $h=\sqrt{\frac23}$. A Barlow packing \cite{CS} is a two-sided stack of complete triangular lattices of edge one with spacing $h$. Each succeeding layer occupies one of the two classes of triangular holes, with no periodicity assumption. We say two sets match within $\epsilon$ on a ball when every point of either set in the ball has a partner in the other set at distance at most $\epsilon$. Partners may lie just outside. They are unique for $2\epsilon<1$.

\begin{lemma}\label{stable}
For some absolute $\epsilon_0>0$, if $Y$ matches a Barlow packing within $\epsilon_0$ on $B_s(x)$, $s>20$, the chambers of $Y$ tile $B_{s-10}(x)$ up to faces. Each chamber of either configuration meeting this ball has a unique counterpart in the other configuration under the vertex matching. The counterpart need only meet $B_{s-9}(x)$. All modified marks in $B_{s-10-a}(x)$, when nonempty, are chamber marks. If two such configurations have corresponding vertices displaced by at most $u$ on a pair $Q,Q'$, then
\begin{equation}\label{stability}
 |b_Q-b_{Q'}|+|m_Q-m_{Q'}|+
 \sum_{v\leftrightarrow v'}|\alpha_v(Q)-\alpha_{v'}(Q')|+V(Q\triangle Q')\le Cu .
\end{equation}
\end{lemma}
\begin{proof}
Two successive layers are a slab of the face-centered cubic lattice
$\frac{1}{\sqrt2}\{m\in\Z^3:\sum m_i\in2\Z\}$ with normal $(1,1,1)$. Before scaling, each unit cube contains a tetrahedron on its four even vertices. Its remaining corner tetrahedra join around odd vertices into regular octahedra. The coordinate sums in each polyhedron differ by at most two, so slabs glue along the common triangular mesh. Each contact triangle is a face. Indeed a layer edge has two common contact neighbors in its plane and one on each side. An interlayer edge has two in each endpoint plane. These are exactly the four incident faces, as one checks on the unscaled edge from $0$ to $(1,1,0)$. All noncontacts have length at least $\sqrt2$ by the slab description and $2h>\sqrt2$.

Choose $2\epsilon_0<\delta$ and $\sqrt2-2\epsilon_0>1+\delta$. Then the wall lists agree away from the rim. Triangulate each model octahedron about any one diagonal and extend vertex displacements affinely on each tetrahedron. The extension $u_0$ is continuous across faces. Finitely many shapes give $\|u_0\|_\infty\le\epsilon_0$ and $\operatorname{Lip}u_0\le C\epsilon_0<\frac12$ on $B_{s-3}(x)$, by integration on segments. Hence $\mathrm{id}+u_0$ is injective. For $z\in B_{s-4}(x)$ the closed ball $\overline B_1(z)$ lies in $B_{s-3}(x)$. Since $\|u_0\|_\infty\le\epsilon_0<1$, the map $y\mapsto z-u_0(y)$ is a contraction of this closed ball into itself. Its fixed point maps to $z$ under $\mathrm{id}+u_0$. Strict support by the faces persists. There are no extra interior walls or sites. Thus the deformed tiles are precisely the chambers in the smaller region. Corresponding convex hulls are within Hausdorff distance $\epsilon_0$, giving the stated margin in either direction. The locality margin gives the claim about marks. The diagonal has served only to interpolate the displacements.

Face normals and dihedral angles vary smoothly near these models, and solid angles follow by spherical excess of the vertex links. The weight $f$ is Lipschitz. Hausdorff distance at most $u$ gives symmetric difference of volume $O(u)$ by the bounded face areas and diameters. Equations \eqref{alphaQ}--\eqref{Q} now give \eqref{stability}.
\end{proof}

\section{A weighted subdivision of the boundary}\label{surface}
We count all shallow sites on the closed surface $\partial D$ at once. This permits a single use of Euler's inequality and avoids a perimeter term for each window. Constants $C$ are independent of the window scale $L$, of $t$ and of the configuration. They may depend on $r_-,r_+$ and fixed local constants. Subscripts indicate additional dependence.

\subsection{A summable flatness error}
\begin{lemma}\label{flat}
Fix $A\ge50$. For $t$ sufficiently large there are errors $e_j\ge0$ for $j\in\Z^3$ at distance at most $A$ from $\partial D$ such that
\begin{equation}\label{flatsum}
 \sum_j e_j\le C_A t .
\end{equation}
If $e_j$ is small, in $B_A(j)$ the boundary is a convex graph in inward coordinates over any support plane touching there. Height, Lipschitz constant and differences of inward unit normals are $O_A(e_j)$. Signed heights, reflections and folds into these half-spaces differ by $O_A(e_j)$ there. Every point in such a half-space in $B_A(j)$ has distance $O_A(e_j)$ from $D$.
\end{lemma}
\begin{proof}
Use \cite[Lemma 6.1, (6.4)--(6.5)]{Liu} at scale $20A$. Changing surface measure from $\partial K$ to $\partial D$ gives an error $E$ at regular boundary points with
\[
 \int_{\partial D} E\,d\HH\le C_A t,\qquad
 B_{120A}(y)\cap\{z_y\ge E(y)\}\subset D\subset\{z_y\ge0\}
\]
for inward support height $z_y$. Take a nearest boundary point $x_j$ and twice the average of $E$ on $\partial D\cap B_1(x_j)$ for $e_j$. Select a regular $y$ in this patch with $E(y)\le e_j$. Regular points have full area \cite[Section 2.2]{Schneider}. The averaging patches have uniformly positive area. Indeed the radial map from the sphere of radius $t$ to $\partial D$ is uniformly bi-Lipschitz. Its radial factor is the reciprocal of the gauge of $K$ on unit vectors, bounded between $r_-$ and $r_+$, and the gauge is $\frac1{r_-}$-Lipschitz. The inverse is radial projection from radii at least $tr_-$. A cap of fixed small chord radius therefore maps into the patch. Bounded overlap gives \eqref{flatsum}.

In a cylinder of radius and half-height $20A$ at $y$, the lower boundary is a convex graph valued in $[0,e_j]$. Increments of length $A$ in opposite directions bound every subgradient by $\frac{e_j}{A}$ on the disk of radius $10A$. This includes nonunique supports. Small rotations to the other supports preserve the graph with inverse projection Lipschitz constant at most two. The larger cylinder supplies the margin. The remaining assertions follow by moving vertically to the graph and using $Tx=x-2z(x)n$ and $Fx=x+2(-z(x))_+n$ for normal $n$.
\end{proof}
We use $A=100L$ for a large integer $L$ chosen later. Excluding $e_j$ above any fixed positive threshold depending on $L$ costs $O_L(t)$ positions. A fixed enlargement of that exceptional set has the same order.

\subsection{The power cells}
Write $d_p=\dist(p,\partial D)$ and $P^*=\{p\in X:d_p<\frac12\}$. Extend $P^*$ by a maximal family of auxiliary sites on $\partial D$ keeping the enlarged set $I$ unit separated. Only $P^*$ constrains this extension. Choose a nearest boundary point $b_p$ for each site. The inscribed ball implies $p=b_p+d_p n_p$ with the inward unit normal $n_p$ at $b_p$ when $d_p>0$. Use the restriction of a power diagram \cite{Aur} to $\partial D$,
\[
 \Phi_p(x)=|x-b_p|^2+\omega(d_p),\qquad
 V_p=\{x\in\partial D:\Phi_p(x)=\min_{q\in I}\Phi_q(x)\}.
\]
For area sums break ties in a fixed order. Maximality puts every boundary point within one of $I$, hence within $\frac32$ of some $b_p$. As $0\le\omega\le\frac14$, $V_p\subset B_2(b_p)$. Neighboring feet are within four and local multiplicities are bounded.

Assign $b_p$ to a nearest integer grid point $j(p)$. A site is \emph{good} if $e_{j(p)}$ is sufficiently small for the following estimates. The remaining $O_L(t)$ sites are exceptional. In inward coordinates at a good foot $b_p=0$ let the graph be $(y,u(y))$, with $\|u\|_\infty+\operatorname{Lip}u\le\epsilon=C_L e_{j(p)}$ on the disk of radius ten. For $|y|\le3$ only feet within eight can compete. For $b_q=(v,u(v))$ write $l=|v|$, $s=d_q$, $z=d_p$. The comparison with $q$ is
\begin{equation}\label{power}
 2y\cdot v+2u(y)u(v)\le l^2+u(v)^2+\omega(s)-\omega(z).
\end{equation}
By normal control and separation, $l\ge c(|s-z|)-C\epsilon\ge.85$.

At equality in \eqref{power} one has
\begin{equation}\label{radiuspower}
 y\cdot\frac{v}{l}\ge\frac{r(z)}2-C\epsilon.
\end{equation}
Indeed, first take $l\ge c(|s-z|)$. If $s\le z$ then
$l+\frac{\omega(s)-\omega(z)}l\ge c(z)-\frac{\omega(z)}{c(z)}=r(z)$.
If $s\ge z$, the convexity $\omega''(s)=2-(1-s^2)^{-\frac32}>0$ gives $\omega(s)-\omega(z)\ge\omega(s-z)$. With $d=c(s-z)$,
\[
 l+\frac{d(1-d)}{l}-1=\frac{(l-d)(l+d-1)}{l}\ge0 .
\]
Restoring the perturbations costs $O(\epsilon)$ by Lipschitz continuity for $l\ge.85$. In particular a fixed disk about the origin belongs to the strict cell, using also strictness at zero in \eqref{power}.

\begin{lemma}\label{degrees}
For a good $p$, let $m_p$ count distinct $q$ such that exactly $p,q$ minimize at some point. The projected cell is a star-shaped disk, $m_p\ge3$, and, with $B(m)=m\tan\frac{\pi}{m}$,
\begin{equation}\label{polygon}
 \HH(V_p)\ge\frac14 B(m_p)r(d_p)^2-C_L e_{j(p)},\qquad
 \sum_{p\ {\rm good}}(6-m_p)\ge-C_Lt .
\end{equation}
Here $m_p$ denotes a degree only in this boundary argument.
\end{lemma}
\begin{proof}
On a ray $y=s'\theta$ meeting equality in \eqref{power}, \eqref{radiuspower} forces $\theta\cdot v$ uniformly positive for $s'\le3$. The perturbation $2u(s'\theta)u(v)$ has Lipschitz constant at most $2\epsilon^2$. Every comparison reaching equality crosses strictly outward exactly once. Since the cell lies in $B_2(b_p)$, a first exit exists on every ray. Strict inequalities on either side of the exit give continuity of its radius. Polar integration and the graph chart show that ties on this boundary have area zero.

At a triple tie the two row vectors $v_1,v_2$ form a matrix with uniformly bounded inverse. Otherwise a sequence with $\epsilon\to0$ and determinant tending to zero gives three distinct collinear limiting feet tied at a point. The middle power function differs from the corresponding convex combination of the outer functions by a constant, zero at the tie. It can never win strictly, contrary to the strict disk just proved, applied to the three limiting competitors. For two solutions $y,y'$ the matrix $M$ satisfies
$|M(y-y')|\le2\sqrt2\epsilon^2|y-y'|$, hence each triple gives at most one point. Double ties are dense on the boundary.

Intersect the half-planes with the counted unit normals $\frac{v}{l}$ at distance $r'=\frac{r(d_p)}2-C\epsilon$ from the origin. This polygon lies in the projected cell. At each exit at least one counted normal reaches the bound in \eqref{radiuspower}, by limits of double ties, and points farther out violate it. Thus the polygon is bounded. For $k$ distinct normals the successive gaps $\theta_i$ belong to $(0,\pi)$. Its area is
$(r')^2\sum_i\tan\frac{\theta_i}2\ge(r')^2 B(k)\ge(r')^2 B(m_p)$
by Jensen's inequality and monotonicity. Projection cannot increase area.

For each good-good pair choose one double tie and join it to both feet by the lifted radial segments. Open segments stay in their own strict cells and segments from one site use different directions. This embeds a simple graph on the sphere $\partial D$. Euler's bound gives at most three times its vertex count in edges. Each exceptional site has boundedly many neighbors. This proves the second inequality.
\end{proof}

\subsection{What is lost at the boundary}
We use the polygon estimate from \cite[(4.5)]{Liu},
\[
 B(m)r(s)^2\ge 2\sqrt3\,W(s)+.094(6-m),\qquad m\ge3,\ m\in\Z,\quad 0\le s\le\frac12 .
\]
At zero it is strict for $m\ne6$ by strict convexity and $B(6)-B(7)<.094<B(5)-B(6)$. Set
\begin{align}
 s_p&=\left(\HH(V_p)-\frac{\sqrt3}{2}W(d_p)-.0235(6-m_p)\right)_+
       \quad(p\text{ good}),\notag\\
 \beta&=\sum_{p\in I\setminus P^*}\delta_{b_p}
          +\sum_{p\ {\rm good}}s_p\delta_{b_p}
          +\sum_{p\in P^*}d_p\delta_{b_p},\qquad \Bt=\beta(1).\label{beta}
\end{align}
The negative part before truncation in $s_p$ is $O_L(e_{j(p)})$ by \eqref{polygon}. Sum, use the degree inequality, and restore exceptional weights at cost $O_L(t)$. Since $W(0)=1$,
\begin{equation}\label{boundary}
 \sum_{p\in P^*}W(d_p)+\#(I\setminus P^*)+\sigma\sum_{p\ {\rm good}}s_p
 \le \sigma S(D)+C_Lt .
\end{equation}
The depth term of \eqref{beta} will be controlled by the extra $.10s$ in \eqref{weights}.

\section{Rigidity at small loss}\label{rigid}
\subsection{The first layer}
Consider a sequence of boundary constructions after rigid motions, converging on fixed disks to the plane $z=0$ with the interior above it. Assume that heights and Lipschitz constants tend to zero, all sites in fixed balls are eventually good, and $\beta$ tends to zero there. Passing to a subsequence on an exhaustion by balls, separation gives local limits of the sites with their shallow labels. The first and third terms of \eqref{beta} exclude auxiliary sites on fixed balls and force shallow depths to zero. The covering estimate of Section~\ref{surface} passes to the limit.

For each limiting shallow site only boundedly many feet can compete. The comparison functions converge to ordinary Voronoi comparisons. Limiting ties lie in finitely many lines on a fixed patch, so the indicators converge almost everywhere. Graph area factors tend uniformly to one almost everywhere by the area formula \cite[Chapter 8]{Maggi}. Pass to a further subsequence with constant degree $m$ at the chosen site. The limiting area satisfies
\[
 \frac14 B(m)\le |V_{\rm lim}|\le\frac{\sqrt3}{2}+.0235(6-m).
\]
The lower bound follows from the local proof of \eqref{polygon} with the actual graph errors, the upper from $s_p\to0$. Strictness at zero gives $m=6$ and equality. Every positive-length limiting edge persists as a neighbor. In a disk about an interior double tie, other comparisons have a strict gap and a segment joining opposite strict winners still contains a double tie. Thus the limiting cell has at most six sides. It contains the disk of radius $\frac12$ and equality forces six tangent sides and equal normal gaps. Every cell is a centered regular hexagon by diagonal extraction. Reflecting sites across successive edges gives the entire triangular lattice, since a path between any two cells can avoid the vertices. Its covering radius $\frac1{\sqrt3}$ forces every other original site to height at least $h=\sqrt{\frac23}$.

\subsection{Propagation through the packing}
\begin{lemma}[One-sided contact weight]\label{oneside}
If a packing contains a complete unit triangular layer at $z=0$, then at each layer site $v$
\[
 \sum_{q:z(q)>0} f(|q-v|)\le3.
\]
Equality forces three contacts at height $h$ over alternating incident triangular holes.
\end{lemma}
\begin{proof}
Take $v=0$. A positive-weight vector of length $l$, horizontal radius $s$ and height $z>0$ has $z\ge h$. A horizontal contact within azimuth $\frac\pi6$ of its projection gives $\sqrt3 s\le l^2$ by separation. Consequently
\[
 z\ge Z(l)=\sqrt{l^2-\frac{l^4}{3}},\qquad
 |Z'(l)|=\frac{|1-\frac23 l^2|}{\sqrt{1-\frac13 l^2}}\le\frac12 .
\]
For lengths $l=1+x$, $k=1+y$ put $u=x+y$. We claim that the smaller azimuthal angle is at least
\[
 \gamma=\frac\pi3(f(l)+f(k))=\frac{2\pi}{3}-\frac{\pi u}{.78},
\]
strictly so when $u>0$. At angle at most $\gamma$ the scalar product is at least
\[ zz'+\sqrt{l^2-z^2}\sqrt{k^2-z'^2}\cos\gamma .\]
For nonnegative cosine this expression is separately concave in the two heights, and for negative cosine it increases in each. Check the corners of $[Z(l),l]\times[Z(k),k]$. An axial corner has squared distance at most
\[
 l^2+k^2-2lZ(k)\le2(1.26)^2-2(1.26)Z(1.26)<.997 .
\]
The first expression increases in both lengths since $Z\le\frac{\sqrt3}{2}$ and $|Z'|\le\frac12$. This excludes coexistence with an axial vector as well.

At the remaining corner the radii are $\frac{l^2}{\sqrt3},\frac{k^2}{\sqrt3}$ and the vertical difference is at most $\frac{|x-y|}{2}$. Separation requires
\begin{equation}\label{angleclaim}
 \cos\gamma\le\frac{l^4+k^4-3+\frac34(x-y)^2}{2l^2k^2}\le-\frac12+3u .
\end{equation}
For the second inequality it suffices to consider $u\le.26$. At fixed $l+k=2+u$ the product $lk$ is smallest at $(1,1+u)$. Thus $(l^2+k^2)^2-l^2k^2$ is largest there. The same pair maximizes $(x-y)^2$ and minimizes $6ul^2k^2$. The desired gap is therefore at least
\[
 6u(1+u)^2-\left((1+u)^4+(1+u)^2-2+\frac34u^2\right)
 =u^2\left(\frac{17}{4}+2u-u^2\right)\ge0 .
\]
For $0<u\le.26$ the derivative of $\cos\gamma$ is at least $\frac{\pi\sqrt3}{1.56}>3$, contradicting \eqref{angleclaim}. For $u\ge.26$ use $\cos\gamma\ge\frac12$ directly. Since $a^2+b^2-ab\le\max(a,b)^2$ for $a,b\ge0$, the squared distance at the corner is at most $\frac{(1.26)^4}{3}+\frac{.26^2}{4}<1$. At $u=0$ the corner estimate excludes angles strictly below $\frac{2\pi}3$.

With at most two neighbors the result is strict. Otherwise order the neighbors by azimuth and sum the consecutive gaps. Each gap dominates the smaller angle for its pair, giving $2\pi\ge\frac{2\pi}3\sum f(l)$. Equality requires three unit vectors at equal gaps. Their pairwise products satisfy
$zz'-\frac12\sqrt{1-z^2}\sqrt{1-z'^2}\ge h^2-\frac16=\frac12$.
Separation forces equality and hence both heights equal $h$. Their projections must then be centers of alternating holes.
\end{proof}

\begin{cor}\label{barlow}
A packing with a complete triangular layer and $\kappa=0$ at every site is a Barlow packing.
\end{cor}
\begin{proof}
The layer contributes six, so both sides attain equality in Lemma~\ref{oneside}. On each layer edge both endpoints choose the same incident hole above the edge. Opposite choices would give two sites at equal height and distance $\frac1{\sqrt3}$. Connectivity forces a whole class of holes. The layer below follows in the same way. The covering radius precludes any extra site between consecutive layers. Iterate in both directions.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.05]
\foreach \j in {0,...,5}{
 \draw[black] (0,0)--(\j*60:1.4)--(\j*60+60:1.4);
 \fill[black] (\j*60:1.4)circle(1.55pt);
 \draw[black,fill=white] (\j*60+30:.80829)circle(2.7pt);}
\foreach \j in {0,2,4}{\fill[black] (\j*60+30:.80829)circle(2.7pt);}
\fill[black](0,0)circle(1.8pt)node[below]{$v$};
\begin{scope}[xshift=4.8cm]
\draw[black] (-1,0)--(0,1.732)--(1,0)--(0,-1.732)--cycle;
\draw[thick,black](-1,0)node[left]{$v$}--(1,0)node[right]{$w$};
\foreach \a in {-1,1}{\fill[black](\a,0)circle(1.8pt);\fill[black](0,\a*1.732)circle(1.8pt);}
\draw[black,dashed] (0,.57735)--(0,-.57735);
\fill[black](0,.57735)circle(2.7pt);\draw[black,fill=white](0,-.57735)circle(2.7pt);
\draw[<->,black](1.6,-.57735)--(1.6,.57735)node[midway,right]{$\frac{1}{\sqrt3}$};
\end{scope}
\end{tikzpicture}
\caption{The larger filled dots mark occupied holes. At equality they alternate around each site. The two possible choices across a common edge are too close to occur together at the same height.}
\end{figure}

\subsection{A criterion independent of the window size}
Fix $H=10a+20$ and $0<\delta_*<\min\{\frac{\epsilon_0}{4},10^{-3}\}$. These choices precede the choice of $L$.
\begin{prop}\label{test}
There are $R_1>20H$ and $\eta,\zeta>0$, independent of $L$, with the following property. Let $j$ lie at absolute height at most $H+1$ from a support plane $\Pi$ and form $Y$ by reflection there. Suppose the boundary over $\Pi$ in a cylinder of radius and half-height $2R_1$ about the projection of $j$ has graph height and slope at most $\zeta$, and all sites with feet in $B_{R_1+10}(j)$ are good. If
\begin{equation}\label{localtest}
 \beta(B_{R_1}(j))+b\sum_{v\in Y\cap B_{R_1}(j)}\kappa_Y(v)<\eta ,
\end{equation}
then $Y$ matches a Barlow packing within $\delta_*$ on $B_{8H}(j)$, with $\Pi$ as a layer. No original site there has height in $[.4,.6]$.
\end{prop}
\begin{proof}
Otherwise take counterexamples with $R_1\to\infty$ and $\eta,\zeta\to0$, allowing $L$ to vary. For good sites, \eqref{beta} includes $s_p\delta_{b_p}$. On each fixed disk the local proof of \eqref{polygon} uses only the actual graph height and slope at the feet, both $O(\zeta)$ after rotation to the local supports, uniformly in $L$. Move the planes to $z=0$ and the projections of $j$ to the origin. Extract simultaneous local limits of originals, shallow sites and reflected sets. The first-layer argument gives a triangular layer and a height gap up to $h>.6$. In particular, classification at height $\frac12$ stabilizes on compact subsets. As $f$ is continuous and vanishes at the cutoff, local finiteness and \eqref{localtest} give zero deficit at every limiting reflected site. Corollary~\ref{barlow} applies. Local convergence on a slightly larger ball gives both conclusions, a contradiction.
\end{proof}

\section{Folded windows and cancellation}\label{cancel}
Choose an integer $L\ge100(R_1+H)$ to be increased later. For $i\in L\Z^3$ put
\[
 g_i(x)=\prod_{\ell=1}^3\left(1-\frac{|x_\ell-i_\ell|}L\right)_+ .
\]
These functions sum to one. At most eight are positive at any point, their support radii are $\sqrt3 L$, and each has Lipschitz constant at most $\frac{\sqrt3}{L}$.

\subsection{An exact count with a reserve}
Use boundary indices $I_b$ within $10L$ of $\partial D$ on either side, and the remaining interior indices $I_d$. Other hats vanish on $D$. For $i\in I_b$ choose a supporting plane at a closest boundary point to $i$. Denote its inward half-space, height, reflection and fold by $H_i,z_i,T_i,F_i$. The fold replaces normal coordinate by its absolute value and is $1$-Lipschitz. Put
\[
 P_i=\{p\in X:z_i(p)<\frac12\},\quad Y_i=X\cup T_i(X\setminus P_i),\quad
 h_i=g_i\circ F_i,\qquad w_i=1 .
\]
For $i\in I_d$ set $Y_i=X$, $F_i=\mathrm{id}$, $h_i=g_i$, $w_i=2$. Unqualified sums use $I_b\cup I_d$. Define
\[
 \Ft=\sum_i w_i\sum_{\nu\in\Mh_{Y_i}}\nu(h_i),\qquad
 \Tt=\sum_i w_i\Dh_{Y_i}(h_i),\qquad
 Z_0=\sum_{i\in I_b}\sum_{p\in P_i}g_i(p).
\]
For a boundary index, $\mu_{Y_i}(h_i)=2\mu_X(g_i)-\sum_{p\in P_i}g_i(p)$ and $\lambda(h_i)=2\int_{H_i}g_i\,d\lambda$. Interior hats lie in $D$. By \eqref{newbal},
\begin{equation}\label{count}
 2(\#X-\rho V(D))=\Ft-\Tt+Z_0+2\rho\sum_{i\in I_b}\int_{H_i\setminus D}g_i\,d\lambda .
\end{equation}
The last term is $O_L(t)$. On nonexceptional indices the gap has thickness at most $C_Le_i$ over area $O(L^2)$ by Lemma~\ref{flat}. Each exceptional index costs $O(L^3)$. Integrality of $L$ permits \eqref{flatsum} on this subfamily.

\begin{lemma}\label{reserve}
For $L\ge6912$ one has $Z_0-.96\Tt\le\sigma S(D)-.04\Bt+C_Lt$.
\end{lemma}
\begin{proof}
The relocated allocation from Lemma~\ref{alloc} and Proposition~\ref{relocate} is supported within five of $p$. On that ball $h_i\ge(g_i(p)-\frac9L)_+$ since $F_i p=p$ and $5\sqrt3<9$. Therefore
\[
 \Tt\ge \sum_{i\in I_b}\sum_{p\in P_i}\left(g_i(p)-\frac9L\right)_+ A(z_i(p)).
\]
Every supporting height at $p$ is at least $d_p$ by the inscribed ball. Thus $P_i\subset P^*$ and $A(z_i(p))\ge A(d_p)$. For $a_p=\sum_{i\in I_b:p\in P_i}g_i(p)$ we obtain
\[
 0\le a_p\le1,\qquad Z_0=\sum_{p\in P^*}a_p,\qquad
 \Tt\ge\sum_{p\in P^*}\left(a_p-\frac{72}{L}\right)A(d_p).
\]
The positive part was taken before replacing heights, so no agreement of the different shallow sets is required.

Since $1-r(s)^2=\frac{4c(s)}{1+c(s)}s^2\le2s^2$, the correction in \eqref{weights} gives $1-W(s)\le1.02s$ and $A(s)\le1.12s$. The expression on the left below is increasing in $a_p$ since $1-.96 A(d_p)>0$. Use $.96(1-\frac{72}{L})\ge.95$ to get
\[
 a_p-.96\left(a_p-\frac{72}{L}\right)A(d_p)
 \le1-.95A(d_p)\le W(d_p)-.044d_p .
\]
Sum and apply \eqref{boundary}. The coefficients of the auxiliary count, excess area and depth are $1,\sigma,.044$, all at least $.04$.
\end{proof}
Consequently it remains to show
\begin{equation}\label{cancelgoal}
 |\Ft|\le\frac{C_*}{L}(\Bt+\Tt)+C_Lt,\qquad C_*\text{ independent of }L .
\end{equation}

\subsection{Localizing a whole signed term}
Let $\psi_j$, $j\in\Z^3$, be the same hats at mesh one. Set
\[
 \Ft_j=\sum_i w_i\sum_{\nu\in\Mh_{Y_i}}\psi_j(F_i c_\nu)\,\nu(g_i\circ F_i),
 \qquad \Ft=\sum_j\Ft_j.
\]
The fine hat multiplies the entire term at its mark. Putting it inside the integral would forfeit the small Lipschitz constant.

\begin{lemma}\label{strip}
One has $|\Ft_j|\le\frac C L$ everywhere. For $j\in D$ farther than $H$ from the boundary, $\Ft_j=0$. For exterior $j$ farther than $H$ the sum of $|\Ft_j|$ is $O_L(t)$.
\end{lemma}
\begin{proof}
A nonzero term requires $F_i c_\nu\in B_2(j)$ and $|i-j|\le\sqrt3 L+a+2<3L$. There are boundedly many coarse indices. The marks for each lie in $B_2(j)$ or $T_iB_2(j)$, the latter possible only at boundary indices. Use zero mass to bound
$|\nu(h_i)|\le\|\nu\|_{\rm TV}\frac{\sqrt3 a}{L}$.

At an interior $j$ as stated all supporting heights exceed $H$. Near $B_2(j)$ the marked family is determined by $X$, and near $T_iB_2(j)$ by $T_iX$, since original sites there before reflection are deep relative to that plane. The margin covers locality and supports. Equivariance gives two identical copies after folding. Interior indices already have weight two and omitted exterior hats vanish on the relevant supports. Thus
\[
 \Ft_j=2\sum_{\nu\in\Mh_X}\psi_j(c_\nu)\,\nu\left(\sum_{i\in L\Z^3}g_i\right)=0.
\]
For an exterior $j$ as stated only boundary indices contribute. Then $|i-j|<3L$ and $H_i\cap B_2(j)\ne\varnothing$. Both $j$ and the contact lie within $13L$ of the boundary and of $j$, respectively. Lemma~\ref{flat} gives $\dist(j,D)\le2+C_Le_j$, impossible except on $O_L(t)$ indices. The uniform bound suffices there.
\end{proof}

\subsection{Comparing all windows at one site}
For $j$ in the remaining strip choose $k=k(j)$ with $g_k(j)\ge\frac18$ and set $J_j=\{i\in L\Z^3:|i-j|\le3L\}$. All these indices are boundary indices, their number is bounded independently of $L$, and their contacts are within $6L+H$ of $j$.

Excluding $O_L(t)$ positions, use Lemma~\ref{flat} to ensure that $|z_k(j)|\le H+1$, the graph in Proposition~\ref{test} has height and slope at most $\zeta$, all feet in $B_{R_1+10}(j)$ are good and on $B_{8H}(j)$ for all $i\in J_j$
\begin{equation}\label{dev}
 |z_i-z_k|+|T_i-T_k|+|F_i-F_k|\le\epsilon_j=C_Le_j<\min(\delta_*,.01).
\end{equation}
These are pointwise differences. For the first bound use a closest boundary point to $j$, whose reference height is $O_L(e_j)$. For goodness enlarge the exceptional set by $R_1+20$. The scale $100L$ covers all these neighborhoods. On the retained set $\Lambda$ one has $\sum_{j\in\Lambda}\epsilon_j\le C_L t$.

For $j\in\Lambda$ let $B_j=\beta(B_{R_1}(j))$ and $T_j=b\sum_{v\in Y_k\cap B_{R_1}(j)}\kappa_{Y_k}(v)$. Write $M_1=\sup_x\#(\Z^3\cap\overline B_{R_1}(x))$. Then
\begin{equation}\label{overlap}
 \sum_{j\in\Lambda}(B_j+T_j)\le M_1\Bt+16M_1\Tt.
\end{equation}
Indeed, for $v\in B_{R_1}(j)$,
\[
 |F_kv-j|\le R_1+2(H+1),\qquad h_k(v)\ge\frac18-\frac{\sqrt3}{L}(R_1+2(H+1))\ge\frac1{16}.
\]
Group the $j$ by their reference $k$ and apply \eqref{newbal} with multiplicity at most $M_1$. This proves \eqref{overlap}. Thus $B_j+T_j\ge\eta$ costs in total at most $\frac{C_*}{L}(\Bt+\Tt)$ by Lemma~\ref{strip}.

\begin{lemma}\label{commonref}
For $j\in\Lambda$ with $B_j+T_j<\eta$ one has $|\Ft_j|\le C\epsilon_j$.
\end{lemma}
\begin{proof}
By Proposition~\ref{test}, $Y_k$ is close to a Barlow model on $B_{8H}(j)$, and no original there has height in $[.4,.6]$. The preimage of any reflected point in $B_{4H}(j)$ is within $4H+2(H+2)<8H$ of $j$. The shallow labels therefore agree by \eqref{dev}. All $Y_i$ match the same model within $2\delta_*$ on $B_{4H-1}(j)$. More importantly, vertices paired directly between $Y_i$ and $Y_k$ differ by at most $\epsilon_j$.

A contributing mark lies within $2+2(H+2)=2H+6$ of $j$. Since $2H+10+a+10<4H-1$, Lemma~\ref{stable} identifies all such terms as chamber terms. Use the reference list $\mathcal Q_j$ of chambers $Q$ in $Y_k$ with $b_Q\in B_{2H+10}(j)$. Each has a corresponding $Q_i$ in every $Y_i$, and every contributing chamber occurs in this list. Including zero terms gives
\[
 \Ft_j=\sum_{Q\in\mathcal Q_j}\sum_{i\in J_j}
     \psi_j(F_i b_{Q_i})\,\widehat\nu_{Q_i}(g_i\circ F_i).
\]
Replace $Q_i,F_i$ by $Q,F_k$ in each summand. The tests differ by at most $\frac{\sqrt3}{L}\epsilon_j$ on the two chambers. The volume difference is bounded by $V(Q\triangle Q_i)$ times the supremum of the test, plus the test difference times $V(Q)$. Paired atoms change by $O(\epsilon_j)$ in coefficient and location by \eqref{stability}. The fine hat changes by at most $2\sqrt3\epsilon_j$. Formula \eqref{Q} now bounds each replacement error by $C\epsilon_j$, even when a mark crosses a support boundary.

If $\psi_j(F_k b_Q)\ne0$, the folded support lies in $B_{a+2}(j)$, where the hats in $J_j$ sum to one. Thus the reference sum for each chamber vanishes,
\[
 \psi_j(F_k b_Q)\,\widehat\nu_Q\left(\sum_{i\in J_j}g_i\circ F_k\right)=0 .
\]
Both lists have bounded size independently of $L$. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{linearTh}]
The counting identity \eqref{count} uses the marked balance of \cite[Proposition 2.1]{Liu}, regrouped as in Proposition~\ref{relocate}.
In Lemma~\ref{reserve} we use the allocation and compensation estimates \cite[Lemmas 3.1 and 5.1]{Liu} together with the polygon bound \cite[(4.5)]{Liu}.
The errors in \eqref{dev} are summable by Lemma~\ref{flat}, which applies the mean deviation estimate \cite[Lemma 6.1]{Liu}.

Combine Lemma~\ref{strip}, \eqref{overlap}, and Lemma~\ref{commonref} summed using \eqref{dev}. This proves \eqref{cancelgoal}. The locality radius and stability tolerance fixed $H,\delta_*$. Next Proposition~\ref{test} fixed $R_1,\eta,\zeta$ independently of $L$. Thus $M_1$ and the constant $C_*$ are fixed. Choose a single integer $L\ge\max(6912,100(R_1+H))$ with $\frac{C_*}{L}\le.02$. Only now choose the flatness thresholds. Their costs enter $C_Lt$. By \eqref{count} and Lemma~\ref{reserve},
\[
 2(\#X-\rho V(D))\le\sigma S(D)-.02(\Bt+\Tt)+C_Lt .
\]
The bounded initial range of $t$ is covered by the disjoint open balls of radius $\frac12$, giving $\#X\le(2r_+t+1)^3$. Divide by two, rescale $D=tK$, and maximize over $X$.
\end{proof}

\section{The threshold for a finite sausage}\label{thresh}
\lead{Second application.}
We return to \eqref{scalar}. Throughout this application $X$ is a finite unit-separated set, $n=\# X$, $K=\conv X$, and $W$ denotes the parallel volume in Theorem~\ref{mainth}. The symbols $m_p$ and $\kappa_X(p)$ again refer to contact weights. We first reduce all radii to a single threshold for each $n$.

Define $r_n>0$ by
\begin{equation}\label{threshold}
 \rho\pi r_n^2\left(n-1+\frac{4r_n}{3}\right)=n,\qquad
 \Star=\frac1{\sqrt{\pi\rho}} .
\end{equation}
The root is unique. The roots decrease to $\Star$ by comparing successive equations at $r_n>\Star$. In Steiner normalization \cite{Schneider},
\[
 W(r)=V(K)+rS(K)+\pi r^2V_1(K)+\frac{4\pi r^3}{3}.
\]
Here $S$ is twice the second intrinsic volume, including in lower dimension. The function $\frac{W(r)}{\pi r^2}-\frac{4r}{3}$ is nonincreasing. Hence $W(r_n)\ge\frac n\rho=L_n(r_n)$ gives the chain bound for $r\le r_n$ and strict increase of $W$ gives $W(r)>\frac n\rho$ for $r>r_n$.

A singleton is immediate. For a planar set of at least two sites,
\[
 \frac{W(r)}{\pi r^2}-\frac{4r}{3}=
 \frac{2\,\operatorname{area}(K)}{\pi r}+\frac{\operatorname{per}(K)}{2} .
\]
Use twice the length for the perimeter of a segment. Oler's planar inequality applies since $r_n\le r_2<\frac{\sqrt3}{\pi}$. We can now take $n\ge4$, so $\Star<r_n<.496$.

\subsection{A site contribution from the exposed part}
A four-center cell is in $K$. A three-center cell has an acute triangular base with circumradius in $[\frac1{\sqrt3},R)$, by the side bounds and the sine rule. Its apex lies above the circumcenter at height at most $\sqrt{R^2-\frac13}=\frac1{\sqrt6}<\Star$. Thus all these cells lie in $K+rB$ when $r\ge\Star$. A two-center sector of length $l>1.10$ lies there too, because the radius of its equatorial disk is below $\Star$. Only exposed cones and short two-center sectors can lose volume. These are precisely the separate scores retained at the end of Section~\ref{cells}.

\noindent We work at $r=r_n$ or at $r=\Star$. The latter radius is treated independently of the finite thresholds and will be used on a subset of $X$. Write
\[
 a=\rho\pi r^2=1+e,\qquad B_0=A_0-a=12b-e,\qquad
 \delta=1-\frac{4r}{3} .
\]
When $r=r_n$, $e=\frac{\delta}{n-\delta}$ and $ne=a\delta$. For $n\ge13$ we have $ne<.369$ and $e<.029$, using the increase of $a\delta$ up to $r=\frac12$. At $\Star$ we have $e=0$.
At $p$ write $v_j=\frac{q_j-p}{l_j}$ with $l_j=|q_j-p|$ for all other centers. On the unit sphere define
\[
 S(u)=\max(0,\max_{l_j<2R}\frac{u\cdot v_j}{l_j}),\quad
 Z=\{S\le R\},\qquad T(u)=\max(0,\max_j u\cdot v_j).
\]
An empty maximum contributes zero. For $l_j<2R$, $|p+Ru-q_j|\ge R$ is equivalent to $u\cdot v_j\le Rl_j$. Thus $p+RZ$ is the spherical part of the closed truncated Voronoi cell of $p$. It agrees with $\partial U_X\cap(p+R\sph)$ up to finitely many points.

Indeed, if $x\in(p+RZ)\cap\operatorname{int}U_X$, then $x$ lies in the interior of the convex hull of its nearest sites $I_x$. Otherwise a separating unit vector $w$ satisfies $(q-x)\cdot w\le0$ for $q\in I_x$, so $|x+sw-q|^2\ge R^2+s^2$ for these sites. All other sites remain farther than $R$ for small $s>0$, contradicting $x\in\operatorname{int}U_X$. Thus $x$ is the circumcenter of four affinely independent sites. Only finitely many such points occur, all isolated in $p+RZ$, so neither area nor boundary arc length changes.

We may add finitely many unit vectors $v$ to the maximum defining $T$ provided $p+.55v\in K$. This leaves $\{T=0\}$ unchanged. The fractions $\frac{|\{T=0\}|}{4\pi}$ sum to one over all sites, by uniqueness of the maximizing site of a generic linear functional.

In $Z$ the segments give radial length at least $\min(R,\frac{r}{\sqrt{1-T^2}})$, by orthogonal projection. Indeed until $T=t_R=\sqrt{1-2r^2}$ the projection length needed is at most $Rt_R<.55$. Above this value the point at radius $R$ is within $r$ of the point at distance $Rt_R$ along the segment, by monotonicity of that distance in $T$. Define
\[
 P(t)=\frac{4\pi\rho}{3}\min\left(R,\frac{r}{\sqrt{1-t^2}}\right)^3,\qquad
 D_0=\frac{4\pi\rho R^3}{3}=\frac{2\pi}{3}.
\]
Use $P(1)=D_0$ by continuity. For a retained two-center sector the contribution per endpoint per radian of azimuth about its axis, multiplied by $4\pi$, before any loss, is
\[
 g(l)=\frac{\pi\rho}{12}l(2-l^2)-A_0(1-Rl)+2bf(l).
\]
Indeed each half has volume $\frac{l(2-l^2)}{48}$ and solid angle $1-Rl$ per radian, and the dihedral term is shared equally. Write $h_l=\sqrt{R^2-\frac{l^2}{4}}$. Charge the loss outside the radius-$r$ tube about the segment,
\[
 J(l)=4\pi\rho\,\frac l2\int_r^{\max(r,h_l)} y(1-\frac{y}{h_l})\dd y .
\]
Here $y$ is distance to the axis. At this distance the available axial length in a half sector is $(\frac{l}{2})(1-\frac{y}{h_l})$ for $y\le h_l$. Put
\[
 C_p=\sum_{l_j\le1.10}\int_{\text{circular arcs of }p q_j}
                  (g(l_j)-J(l_j))\dd\phi .
\]
The azimuthal measure here is the central angle in the equatorial disk. Under projection from $p$, an equatorial arc becomes an arc of $\partial Z$ on $u\cdot v_j=Rl_j$, with the same azimuth about $v_j$. This follows by writing the points of the arc as $p+Ru$ and imposing equality of the two distances.

\noindent In \eqref{scalar}, keep the indicated scores and subtract the losses just bounded. In an exposed cone the scaled radial volume is at least $P(T)$ per unit solid angle in the $4\pi$ normalization. Distribute the constant $a\delta$ by the exterior angles. Write $\cost_p$ for the contribution chosen at $p$. Taking $\cost_p=\cost_p^{(0)}$ initially gives
\begin{align}
 \rho W(r)-a(n-\delta)&\ge\sum_p\cost_p,\label{site}\\
 4\pi\cost_p^{(0)}&=4\pi\big(b(12-m_p)-e\big)+C_p
   +\int_Z(P(T)-A_0)\dd u+a\delta|\{T=0\}| .\label{qdef}
\end{align}
In particular $\cost_p$ is a term in a global estimate. Its interpretation does not require a local Kepler inequality at $p$. If $p+(R-r)B\subset K$, then $p+RB\subset K+rB$. We may choose $\cost_p=\cost_p^{\mathrm{full}}$, defined by replacing $P(T)$ by $D_0$ throughout $Z$ and setting $J=0$ at this endpoint in \eqref{qdef}. Each half of a two-center sector is assigned to its own endpoint, so these choices can be made independently at different sites.

\lead{Strategy.}
At $r=\Star$ we will make all contributions nonnegative. At $r=r_n$ the identity $a(n-\delta)=n$ leaves no fixed error available. A site with $m_p>11$ may contribute as little as $-e$. We obtain local lower bounds for the remaining sites and then compare their sum with the number and boundary area of the high-weight sites.

\section{From exposed patches to equal spherical caps}\label{flux}
We use a spherical divergence calculation to remove the unequal distances from the boundary of $Z$. Write $\area(s)$ and $\per(s)$ for the area and perimeter of the union of closed angular caps of radius $s$ about the directions in $T$. Perimeters at isolated tangencies are taken by continuity.

\noindent Put $c=.521$, $\phi_0=\arccos c$, $t_R=\sqrt{1-2r^2}$. For $0\le t\le t_R$ define
\[
 H(t)=a\left(t-\frac{4r}3\frac{t}{\sqrt{1-t^2}}\right),\qquad
 F(t)=H(t)-B_0(1-t)+2b .
\]
Extend $F$ beyond $t_R$ by its tangent of slope $A_0-D_0$, and take the positive part on $[c,1]$, denoted $F_+$. In particular $F'=A_0-P$ before taking the positive part. We shall use
\begin{align}
 &F(c)>0,\quad .0200<F(R)<.023,\quad F'(R)<-.34,\quad F(.76)<0,\label{fcons}\\
 &\frac{F_+(t)}{\sqrt{1-t^2}}\le\frac{F(R)}{\sqrt{1-R^2}}\quad (R\le t<1),\label{frac}\\
 &g(l)-J(l)\ge F(R)\qquad(1\le l\le1.10).\label{arc}
\end{align}
The choice of the additive constant in $F$ is forced by a unit segment. It yields
\[
 F(R)=a\delta-A_0(1-R)+2b .
\]
For \eqref{frac}, concavity bounds the positive part by that of the tangent at $R$. Its zero is below one, so its positive part divided by $\sqrt{1-t^2}$ decreases. For \eqref{arc}, first $g(1)-J(1)=F(R)$. In fact $h_1=\frac12$ and the scaled retained volume integral per radian is $2\pi\rho(\frac{r^2}{2}-\frac{2r^3}{3})=a\delta$. Subtract $A_0(1-R)$ and add $2b$. As $h_l$ decreases, $J(l)\le lJ(1)$, while $J(1)<.004$ and concavity gives $g(l)\ge g(1)+.10(l-1)$. The numerical checks are described in Section~\ref{cert}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=.98]
\begin{scope}
\clip (2.85,2.35125)--(4,2.35125)--(4,3.3)--cycle;
\foreach \u in {2.85,2.97,...,5.1}{\draw[thin] (\u,2.35125)--++(-1,1);}
\end{scope}
\draw[thick,black] (0,0)--(4,0)--(4,3.3)--cycle;
\draw[black,thick,dashed] (-.2,2.35125)--(4.6,2.35125) node[right] {$y=r$};
\draw[black,<->] (0,-.32)--(4,-.32) node[midway,below] {$\frac{l}{2}$};
\draw[black,<->] (4.32,0)--(4.32,3.3) node[pos=.42,right] {$h_l$};
\draw[black] (3.71,2.76)--(2.48,3.3) node[left]{\small loss};
\fill[black] (0,0) circle(1.8pt) node[left] {$p$};
\fill[black] (4,0) circle(1.8pt) node[below right] {$o$};
\node[anchor=west,text width=6.4cm,align=left] at (6.05,1.50) {\small\textbf{One half of a circular sector.}\\[4pt] In a meridian section $o$ is the pair midpoint. The hatched triangle is charged as loss. Other points of the hull can only decrease that loss. The vertical scale is schematic.};
\end{tikzpicture}
\caption{The two-center term in the site contribution. The loss bound is exact at a unit step of a straight chain.}\end{figure}

\lead{The flux computation.}
On a region where $T=t=u\cdot v>0$ is realized by one vector, use the spherical vector field
\[
 Y_G=\frac{G(t)}{1-t^2}\nabla_{\sph} t .
\]
Its divergence is $G'(t)$ since $|\nabla t|^2=1-t^2$ and $\Delta_{\sph}t=-2t$. If $G\ge0$, the two outward fluxes at an interface of maximizers sum to a nonpositive quantity. Indeed on the side $t_i\ge t_j$ the outward conormal is opposite to $\nabla(t_i-t_j)$. Duplicate directions may be identified. All partitions here use finitely many circular arcs.

For $c\le d<R$, apply this calculation with $G=F_+$ on $Z\cap\{T>d\}$. Concavity of $F$ and \eqref{fcons} give $F_+(d)=F(d)>0$. We have $F_+'(t)\ge A_0-P(t)$ almost everywhere on $(d,1)$, including beyond the zero of $F$. The level $T=d$ lies in the interior of $Z$ since $S\le T$. Thus no part of its flux is omitted. The flux across $T=d$ is negative with magnitude $\frac{F(d)}{\sqrt{1-d^2}}$ per unit length. On $\partial Z$ an arc of length parameter $l$ has $u\cdot v_i=Rl$, hence $T\ge Rl$. Its line element is $\sqrt{1-R^2l^2}\dd\phi$. By \eqref{frac} the outgoing flux costs at most $F(R)\dd\phi$, paid by \eqref{arc}. For $l>1.10$ the field vanishes there. We obtain
\begin{equation}\label{outer}
 C_p+\int_{Z\cap\{T>d\}}(P(T)-A_0)\dd u
 \ \ge\ \frac{F(d)}{\sqrt{1-d^2}}\operatorname{length}\{T=d\}.
\end{equation}
To obtain \eqref{outer} at $d=R$, let $d\uparrow R$. The integral converges by bounded convergence since $\{T=R\}$ has area zero. The level lengths are continuous for $0<d<1$, by parametrizing each circle and using dominated convergence away from its finitely many intersections with other circles. This limit accounts for arcs common to $\{T=R\}$ and $\partial Z$.

For $0<T<c$ take $G=H$, which is nonnegative there and vanishes at zero. Now $H'=a-P$, so
\[
 \int_{0<T<c}(a-P(T))\dd u
 \ \le\ \frac{H(c)}{\sqrt{1-c^2}}\operatorname{length}\{T=c\}.
\]
On $T=0$, $a-P(0)=a\delta$ cancels exactly in \eqref{qdef}. Since $S\le T$, the region $T\le c$ lies in $Z$. Combining the last two bounds at $c$ gives
\begin{equation}\label{caps}
 4\pi\cost_p^{(0)}\ge B_0(\area(\phi_0)-\lambda_e\per(\phi_0))-4\pi b m_p,\qquad
 \lambda_e=\frac{1-c-\frac{2b}{B_0}}{\sqrt{1-c^2}} .
\end{equation}
Here the area term uses $4\pi(b(12-m_p)-e)=4\pi B_0-4\pi b m_p$. The coefficient of the perimeter before factoring out $B_0$ is $\frac{F(c)-H(c)}{\sqrt{1-c^2}}=-B_0\lambda_e$. The right hand side vanishes for a single cap of unit weight.

\subsection{Parallel sets and their corners}\label{parallels}
For the two estimates below we record the common differential inequality. At a regular radius $0<s<\frac\pi2$ the moving boundary has unit normal speed. Its exterior turns at the concave corners are $-\beta_j$ with $0<\beta_j<\pi$. The first variation and Gauss--Bonnet \cite{Carmo} give
\begin{equation}\label{GB}
 \area'=\per,\qquad
 \per'=\cot s\,\per-\sum_j2\tan\frac{\beta_j}{2}
 \ \le\ 2\pi\chi-\area ,
\end{equation}
where $\chi$ denotes the Euler characteristic. Indeed each arc gains length at rate $\cot s$ per unit length away from its endpoints. At an intersection both normal velocities equal one, so the tangential loss on each arc is $\tan\frac{\beta_j}2$. Use $2\tan\frac{\beta_j}2\ge\beta_j$.

For distinct centers, changes of intersection pattern below $\frac\pi2$ occur at finitely many tangencies or triple intersections. Coincident directions have already been combined. By parametrizing each circle, the endpoint functions are piecewise inverse cosines. At a tangency the singularity of the derivative is at worst of inverse square-root type. Area and total arc length are continuous at these radii. Thus \eqref{GB} may be integrated piecewise with matching limits. At $\frac\pi2$ we use only area continuity, which follows by dominated convergence.

\begin{lemma}\label{parallel}
Set $s_e=\phi_0-\arctan\lambda_e$. If the union at $\phi_0$ is not the whole sphere and $A_i$ are the component areas at radius $s_e$, then
\[
 \area(\phi_0)-\lambda_e\per(\phi_0)
 \ge\sum_i\left[2\pi+\sqrt{1+\lambda_e^2}(A_i-2\pi)\right].
\]
\end{lemma}
\begin{proof}
If the initial number of components is $N$, then $\chi\le N$ up to $\phi_0$ since each component has boundary and enlargement cannot create a component. With $z=s-s_e$ differentiate
\[
 (\area(s)-2\pi N)\cos z-\per(s)\sin z .
\]
Its derivative is $(2\pi N-\area-\per')\sin z\ge0$ by \eqref{GB}. Evaluate at both endpoints and divide by $\cos(\phi_0-s_e)$.
\end{proof}

\section{A planar graph of directions}\label{graph}
\noindent We call a direction to a site at distance $l_i<1.26$ a weighted direction. For any subset of $k$ such directions let $m=\sum f(l_i)$ within the subset. Put $\theta=34^\circ$, $t=\cos\theta$ and let $s$ be the area of the union of the $k$ caps of radius $\theta$. This intermediate radius serves two purposes. It is small enough that edges of the overlap graph cannot cross, and enlargement by $11^\circ$ then gives the area bound at $45^\circ$ needed in Section~\ref{comparison}. For $k\ge2$ we shall use the bound
\begin{equation}\label{small}
 s\ge s_k(m)=1.07418 k-.05514 E-.425\cdot.26\min(k-1,7)(k-m).
\end{equation}

Use $E=1$ for $k=2$ and $E=3k-6$ for $k\ge3$. Only one refinement will be needed. If
\begin{equation}\label{miss}
 k\in\{9,10\},\qquad m\ge k-.6,\qquad
 \exists\,u_0\in\sph\ \text{such that}\ u_0\cdot v_i\le.065\ \text{for every selected direction},
\end{equation}
one may take $E=3k-9$.

\lead{Graph.}
Join directions at angular distance at most $2\theta$ by shorter great circle arcs. The scalar product of two distinct directions is at most
\[
 \frac{l_i^2+l_j^2-1}{2l_i l_j}\le u=1-\frac1{2(1.26)^2}<t^2 ,
\]
using monotonicity in both lengths. This implies planarity. If disjoint edges crossed, the two Euclidean chords would have points on the same positive ray, both of norm at least $t$. Their scalar product would be at least $t^2$ although it is a convex combination of scalar products at most $u$. No direction can lie on another edge since the minimum separation is greater than $\theta$.

The degree is at most seven. For two neighbors of a vertex write $x,y$ for their scalar products with it, and $v=\cos(2\theta)$. Their azimuths differ by an angle whose cosine is at most
\[
 \frac{u-xy}{\sqrt{(1-x^2)(1-y^2)}},\qquad v\le x,y\le u.
\]
Its maximum is at a corner since the derivative in $x$ has the sign of $ux-y$, and likewise in $y$. All four values are below $.64<\cos(\frac{\pi}{4})$.

\lead{Lenses.}
Let $w(z)$ be the area of intersection of two $\theta$-caps with center scalar product $z\ge v$. With $h=\arccos(\cot\theta\sqrt{\frac{1-z}{1+z}})$ we have
\[
 w(z)=4\left(\arcsin\big(\sqrt{\frac{1+z}{2}}\sin h\big)-t h\right),\qquad
 w'(z)=\frac{2\sqrt{1-\frac{2t^2}{1+z}}}{\sqrt{1-z^2}} .
\]
For instance split the lens at the bisector. In polar coordinates about one center, the portion of its cap beyond the bisector has azimuth between $-h$ and $h$. Its radial cutoff at that bisector has cosine
$\frac{\cos y}{\sqrt{\tan^2(\frac d2)+\cos^2 y}}$ at azimuth $y$, where $d=\arccos z$. Integration gives the stated formula.

We claim
\[
 w(z)\le .05514+.425(l_i+l_j-2).
\]
At fixed $\xi=l_i+l_j-2$ the upper bound on $z$ is largest when the product $l_i l_j$ is smallest, by writing it as $\frac{(2+\xi)^2-1}{2l_i l_j}-1$. For $0\le\xi\le.26$ this gives $z\le\frac{1+\xi}{2}$. The derivative $w'$ is increasing, $w(.5)<.05514$ and $w(.63)-w(.5)<.425\cdot.26$, so the secant suffices. For $\xi\ge.26$ the maximizing pair is $1.26$ and $x=.74+\xi$. The derivative of the resulting scalar product in $x$ is
$\frac{x^2+1-1.26^2}{2\cdot1.26 x^2}\le\frac{1}{2\cdot1.26^3}<\frac14$. Now $\frac{w'(u)}4<.425$.

Each cap has area greater than $1.07418$. Subtract all pair intersections, using the edge and degree bounds and $\sum_i(l_i-1)=.26(k-m)$. This proves \eqref{small}. In particular the lower estimate with $k\ge8$ increases with $k$ at fixed $m$.

\subsection{The refinement for a missing direction}
Under \eqref{miss} we have $\sum_i(l_i-1)\le.156$ and every pairwise scalar product is at most $.578$ by the preceding length-sum bound. Every triangular face uses the small side of its boundary. Indeed a vector in the smaller triangle is the normalization of a convex combination of its vertices with norm at least $\sqrt{\frac{1+2v}{3}}>u$. It has scalar product at least that norm with some vertex. Thus no other graph vertex can lie there.

Every such spherical triangle has area greater than $.44$. For its three scalar products $x,y,z\in[v,.578]$ the solid-angle formula \cite{VS} gives
\[
 2\arctan\frac{\sqrt{1-x^2-y^2-z^2+2xyz}}{1+x+y+z}.
\]
The radicand is separately concave and positive at all corners, hence positive throughout the box. The square root remains separately concave. Division by a positive affine function keeps the minimum at an endpoint of each coordinate interval, since a ratio at a convex combination is bounded below by the smaller endpoint ratio. There are only four corner types.

Take $u_0$ as north. Every arc lies below height $\frac{.065}{t}<.08$ by normalizing its chord. If the graph had at least $3k-8$ edges it would be connected by the disconnected planar bound. Euler's formula gives at least $2k-6$ faces and total face length excess over three at most two, counting boundary walks with multiplicity. The north face contains the cap above height $.08$ of area $2\pi(1-.08)$. It cannot be triangular. Every point of a small triangle has height at most $.065\sqrt{\frac{3}{1+2v}}$ by the same convex-combination bound.

The north face has at most five edges and perimeter at most $10\theta$. By spherical isoperimetry \cite{Osserman} the smaller of its area and complementary area is at most
\[
 2\pi\left(1-\sqrt{1-\left(\frac{5\theta}{\pi}\right)^2}\right)<4.22.
\]
Repeated edges can only overestimate its perimeter. The smaller part must be the complement. Yet at least $2k-8\ge10$ triangular faces lie there, with total area exceeding $4.4$. This proves the refinement.

\section{A comparison retaining the exterior angle}\label{comparison}
\noindent At a fixed site $p$ let $\area(s),\per(s)$ be as in Section~\ref{flux} for a finite list defining $T$. Write
\[
 U_t=|\{T\le t\}|,\qquad U=U_R,\qquad \Nn=U_0,\qquad
 \capo=2\pi(1-R),\qquad a_0=\frac{\pi}{4} .
\]
Thus $U_t=4\pi-\area(\arccos t)$ for $0\le t<1$. Let $k'$ be the number of connected components of the union of the closed $a_0$-caps. A tangency joins components.

\begin{lemma}\label{chord}
Let $g\ge k'$. Suppose either $g\ge2$ or both $g=k'=1$ and $U\ge\capo$. With $C=4\pi-2\pi g$ one has
\begin{align}
 U_t&\le C+\frac{(U-C)t}{R}+(\Nn-C)(\sqrt{1-t^2}-t),\quad 0\le t\le R,\label{uc}\\
 \per(a_0)&\ge (U-C)-\frac{\Nn-C}R.\label{pc}
\end{align}
\end{lemma}
\begin{proof}
Set $w(s)=4\pi-\area(s)$ on $[a_0,\frac{\pi}{2}]$. While the sphere is not covered, \eqref{GB} gives $w''+w\ge C$, since the Euler characteristic is at most $g$. When $g\ge2$ this remains true after coverage. The right side of \eqref{uc}, with $t=\cos s$, solves $q''+q=C$ and agrees with $w$ at both endpoints. Hence $w\le q$ by the one-dimensional maximum principle on an interval of length less than $\pi$. For example divide $w-q$ by a positive cosine centered at the midpoint of the interval. Its derivative multiplied by that cosine squared is nondecreasing. This also applies across exceptional radii by continuity of the first derivative in the open interval.

When $g=1$ and coverage occurs before $\frac{\pi}{2}$, $\Nn=0$. In that case
\[
 q(s)=2\pi(1-\sin s)+\frac{(U-\capo)\cos s}{R}\ge0
\]
by the restriction on $U$. Apply the same comparison up to first coverage, then use $w=0$. Finally differentiate the comparison from the right at $a_0$, where equality holds. Since $w'(a_0)=-\per(a_0)$ this gives \eqref{pc}. \end{proof}

\medskip
\lead{Substitution in the site inequality.}
The exterior angle enters the volume calculation with the coefficient $a\delta$. Bounding the missing area by isoperimetry alone can lose almost all of that correction for small $n$. The preceding lemma keeps both endpoint areas and the corresponding perimeter information.

\noindent Write $P_0=\frac{4\pi\rho r^3}{3}$ and $F_R=F(R)$. Suppose the actual scaled radial volume per unit solid angle is at least $P(T)+z$ on $\{T\le R\}$ for some $z\ge0$. Since $S\le T$, this region lies in $Z$ and is disjoint from $Z\cap\{T>R\}$ used in \eqref{outer} at $d=R$. Integrating the gain over its area $U$ permits the choice
\[
 \cost_p=\cost_p^{(z)}:=\cost_p^{(0)}+\frac{zU}{4\pi}
\]
in \eqref{site}. We choose just one contribution at each site, so the gain is never added to $\cost_p^{\mathrm{full}}$. We use $z>0$ only when the normal cone has zero area. Combining \eqref{outer} at $R$ with integration by layers gives
\begin{align}
 4\pi\cost_p^{(z)}\ge{}&4\pi\big(b(12-m_p)-e\big)+\left(\frac{P_0}{R^3}-A_0+z\right)U \notag\\
 &-\int_0^R P'(t)U_t\dd t+\frac{F_R}{R}\per(a_0)+a\delta\Nn .\label{layer}
\end{align}
For the integral over $\{T\le R\}$ use
$P(T)=P(R)-\int_T^R P'(t)\,dt$ and interchange the two integrals. Here $P(t)=\frac{P_0}{(1-t^2)^{\frac32}}$ for $t\le R$. Set
\[
 x=\frac{A_0-a-2b}{4\pi R},\qquad
 y=\frac{2A_0(1-R)-4b-a(1-\frac{2r}{3})}{4\pi}.
\]
Substitute \eqref{uc}--\eqref{pc} into \eqref{layer}. The integrals of $P'(t)$ against $1,t,\sqrt{1-t^2}$ on $[0,R]$ are respectively $P_0(R^{-3}-1),P_0,\frac{3P_0}{2}$. Collecting coefficients gives
\begin{equation}\label{linear}
\cost_p^{(z)}\ge x(4\pi-U-g\capo)+y(\Nn-C)
                    +b(g-m_p)+\frac{zU}{4\pi}.
\end{equation}
In particular the sign of $y$ matters. For $g=1$ and $y<0$ we need an \emph{upper} bound on $\Nn$. For $g=2$ and $y<0$ the term $y\Nn$ can be negative.

\lead{Spherical enlargement.}
For any nonempty finite cap union of area $s$, its angular $d$-neighborhood has area at least
\[
 I_d(s)=2\pi\left(1-\cos\left(\min\{\pi,\arccos(1-\frac{s}{2\pi})+d\}\right)\right).
\]
This follows from spherical isoperimetry \cite[(4.2)]{Osserman} by integrating $\area'=\per\ge\sqrt{\area(4\pi-\area)}$ up to coverage. The function is increasing and concave, as seen by expanding the cosine on the unsaturated interval. For a lower bound $s$ at $\theta=34^\circ$ define
\[
 u(s)=4\pi-I_{a_0-\theta}(s),\qquad
 \nu(s)=4\pi-I_{\frac{\pi}{2}-\theta}(s).
\]
Thus $U\le u(s)$ and $\Nn\le\nu(s)$. We use the same functions on a selected component by enlarging just the caps belonging to that component.

\subsection{A second estimate when little area is uncovered}\label{uncovered}
\noindent A different bound from \eqref{layer} will cover $U\le\capo$ and the case of multiple components at sites of weight at least seven. We will apply it only with $0\le U\le5$. With $\beta=\arccos(1-\frac{U}{2\pi})$, spherical enlargement gives
\[
 U_t\le E_t(U)=2\pi\left(1-\cos\big((\beta+\frac{\pi}{4}-\arccos t)_+\big)\right),\qquad 0\le t\le R .
\]
Also $\per(a_0)\ge\sqrt{U(4\pi-U)}$. Dropping the nonnegative normal term yields
\begin{align}
 \cost_p^{(z)}&\ge b(12-m_p)-e+\mathcal B(U,z),\label{iso}\\
 4\pi\mathcal B(U,z)&=(z-A_0)U+P_0\left(\frac{U}{R^3}-J(U)\right)
                 +F_R\sqrt{2U(4\pi-U)},\notag\\
 J(U)&=\int_0^R 3t(1-t^2)^{-\frac52}E_t(U)\dd t .\notag
\end{align}
For fixed $t$, $E_t$ is convex in $U$. In fact, with $v=1-\frac{U}{2\pi}$ and $d=\arccos t-\frac{\pi}{4}$, its positive branch divided by $2\pi$ is
$1-v\cos d-\sqrt{1-v^2}\sin d$. For $d>0$ it joins zero with zero slope. Hence $\mathcal B$ is concave in $U$ and vanishes at zero. On $[0,u_*]$ only the endpoint values need checking. The coefficient $\frac{U}{R^3}-J(U)$ is nonnegative since $E_t(U)\le U$.

For evaluation put $\alpha=\cos(\beta+\frac{\pi}{4})$ and $\eta=\sin(\beta+\frac{\pi}{4})$. On $t\ge\max(0,\alpha)$ one has $E_t(U)=2\pi(1-\alpha t-\eta\sqrt{1-t^2})$, so
\[
 J(U)=2\pi\left[\frac{1-\alpha t^3}{(1-t^2)^{\frac32}}
            -\frac{3\eta}{2(1-t^2)}\right]_{\max(0,\alpha)}^R .
\]

\lead{More than one component.}
Let $s$ be a certified lower bound on the combined area at $\theta$, and $h_0=2\pi(1-\cos\theta)$. For $s\ge2h_0$ and $k'\ge2$ we have
\begin{equation}\label{split}
 U\le 4\pi-\capo-I_{a_0-\theta}(s-h_0).
\end{equation}
Indeed, partition the components at $a_0$ into two nonempty groups. The corresponding areas at $\theta$ are each at least $h_0$. Their enlargements to $a_0$ have disjoint interiors. Reduce the two input areas if needed to have sum $s$ and use concavity to put one at $h_0$.

\section{Local bounds for all contact weights}\label{locals}
\subsection{A gain from interior depth}\label{depths}
Here $T$ uses only true directions. Put $h=\min T$ on the unit sphere. Then $p+hB\subset K$ by support functions. We need only one trial insertion, an equilateral triangle. For $9<m=m_p\le11$ put
\begin{align*}
 l&=1+\frac{.26(m-9)}3,\qquad
 H_3(m)=\frac l2\sqrt{1-\frac1{3l^2}}-\frac1{\sqrt3\,l}\sqrt{1-\frac{l^2}4},\\
 h_*(m)&=\min\{.065,\max(0,H_3(m))\}.
\end{align*}
For $m\le9$ put $h_*(m)=0$. This function is nondecreasing. We claim $h\ge h_*(m)$. Otherwise keep just $p$ and its weighted neighbors. Perpendicular to a minimizing direction place an equilateral triangle of circumradius $\frac1{\sqrt3}$, centered on that ray, with its vertices at distance $l'<l$ from $p$ sufficiently close to $l$. Its side is one. The directions tilt by $\arcsin\frac1{\sqrt3\,l'}$. The expression $H_3(m)$ is the cosine of $\arccos\frac l2+\arcsin\frac1{\sqrt3\,l}$, so each new direction is farther than $\arccos\frac{l'}2$ from every old one. This suffices at all neighbor distances $s\ge1$ since
\[
 l'^2+s^2-1-l'^2s=(s-1)(s+1-l'^2)\ge0 .
\]
But $m+3f(l')>12$, contradicting Hales's weighted kissing bound.

\lead{The radial estimate.}
When $m\ge7$ we have $n\ge8$, hence $r<.486$. If $p+dB\subset K$ with $0\le d\le.065$, a gain $z=2d$ is allowed in \eqref{layer}. To see this fix a direction $u$ with $t=T(u)\le R$. With $p$ translated to zero, take a realizing unit vector $v$ if $t>0$. The hull contains $\operatorname{conv}(dB,v)$. For $0\le L\le R$, test $Lu$ against the support function $\max(d,v\cdot w)+r$ of this enlarged hull. At fixed $\xi=v\cdot w$ the maximal $u\cdot w$ is $t\xi+\sqrt{1-t^2}\sqrt{1-\xi^2}$. If $t\ge d$ the strongest constraint occurs at $\xi=d$, since the excess increases up to $d$ and has derivative at most $Lt-1<0$ for $\xi>d$. At $d$ replace $\sqrt{1-d^2}$ by one to weaken the available radial bound. If $t<d$ the ball alone gives radius $r+d$. In either case we can use the lower radial bound
\[
 \min\left(R,\frac{r+d}{\sqrt{1-t^2}+td}\right).
\]
For $t<d$ the denominator is at least one. At $t=0$ the claimed gain is trivial since $d=0$ whenever such a direction occurs.

\noindent Write $w=\sqrt{1-t^2}$. The derivative of the untruncated fraction in $d$ is
$\frac{w-rt}{(w+td)^2}$. For $t\le\frac12$ it is at least $\frac{1-\frac{.486}{\sqrt3}}{(1.065)^2}$. For $\frac12\le t\le R$ it is at least $\frac{1-.486}{\frac{\sqrt3}{2}(1.065)^2}$. Both exceed $\frac12$. Since $4\pi\rho r^2\ge4$, the scaled cubic contribution increases by at least $2d$ until truncation. At truncation $D_0-P(R)>.13$ suffices. This proves the gain.

\subsection{The contributions needed in the global sum}
At the finite radius $r_n$ define
\[
\begin{array}{c|cccc}
 n&4\text{--}12&13\text{--}16&17&\ge18\\\hline
 \targ&0&.003&.006&.008
\end{array}
\]
At $\Star$ take the target zero. The last interval of the numerical verification includes $\Star$ for any cardinality.
Call a site deep if $m_p>11$, and let $D$ be the set of such sites. If $q\in D$ then $q+\frac12 B\subset K$. Indeed in every unit direction $u$ at least one weighted neighbor $w$ of $q$ satisfies $|w-q-u|<1$. Otherwise adjoining $q+u$ to $q$ and its weighted neighbors contradicts the weighted kissing inequality at $q$. Hence $(w-q)\cdot u>\frac{|w-q|^2}{2}\ge\frac12$, proving the inclusion.

\begin{lemma}\label{local}
The choices in \eqref{site} can be made, allowing limits, so that each site outside $D$ has $\cost_p\ge0$. In addition, for every $q\in D$ one has at $p\notin D$
\begin{equation}\label{localpay}
 \cost_p\ge \min\{\targ,\frac{.062}{|p-q|}\}.
\end{equation}
At a deep site one may choose $\cost_p=\cost_p^{\mathrm{full}}$, which satisfies
\begin{equation}\label{deep}
 \cost_p^{\mathrm{full}}\ge b(12-m_p)-e+\tau a_p,\quad
 \tau=\frac{D_0-A_0}{4\pi R^2}>.1055,\quad a_p=R^2|Z|.
\end{equation}
\end{lemma}
\begin{proof}
For $p\in D$ we have $p+RB\subset K+rB$. In $\cost_p^{\mathrm{full}}$ the exposed term is $(D_0-A_0)|Z|/(4\pi)=\tau a_p$, and the retained two-center terms are nonnegative by \eqref{arc} and $J(l)\ge0$. Notice that $D\ne\varnothing$ requires $n\ge13$.

For $p\notin D$ the estimate for the nearest site of $D$ implies \eqref{localpay} for all of $D$. If $D$ is empty we require only nonnegativity. The tests in Section~\ref{cert} verify them over full weight intervals. We distinguish a sparse case, which includes straight chains, from the cases where two or more weighted directions are in one component. The table lists the tests by contact weight $m_p$ and number $k'$ of components at angular radius $\frac{\pi}{4}$. The first row is handled directly. The remaining rows correspond to the program branches.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}llll@{}}
\hline
Weight & Components & Estimate & Branch\\\hline
$m_p\le7$ & At most one weight in each & \eqref{caps}, Lemma~\ref{parallel} & direct\\
$m_p\le7$ & $k'=1$, at least two weights & \eqref{testch}, \eqref{testiso} & \texttt{light}\\
$m_p\le7$ & $k'=2$, one with at least two & \eqref{testtwo} & \texttt{two}\\
$7\le m_p\le11$ & $k'\ge2$ & \eqref{split}, \eqref{testiso} & \texttt{split}\\
$7\le m_p\le11$ & $k'=1$ & \eqref{testch}, \eqref{testiso} & \texttt{heavy}\\\hline
\end{tabular}
\end{center}
Either argument is allowed at weight seven. Only the low-weight argument augments the list of directions.

\lead{Weight at most seven.}
Start with all true directions. For any pair of them at angular distance $d\le90^\circ$, include the shorter great circle arc, in the sense of arbitrarily fine finite samples. The chord of the unit vectors stays at distance at least $R$ from the origin. Also join pairs with $90^\circ<d\le132^\circ$ by adding the two directions at distances $45^\circ$ on either side of the midpoint along the arc. These rays meet the chord at radius $\frac{\cos(\frac d2)}{R}>.55$. The chain of successive angular steps is at most $90^\circ$, so the closed $45^\circ$-caps connect the pair.

If $D$ is nonempty, choose a nearest $q\in D$ and put $L=|q-p|$. Include a finite net in the angular disk of radius $\arcsin(\frac{1}{2L})$ around its direction, letting the mesh tend to zero. The rays meet $q+\frac12 B$ at a point of radial distance at least $\sqrt{L^2-\frac14}>R$ (use the point of closest approach). Each added direction is connected to a true direction at cap radius $45^\circ$. There are now at most two components at that radius. Otherwise three original directions from distinct components would be pairwise more than $132^\circ$ apart, impossible by squaring their sum. No artificial direction gives an extra weight. In this paragraph and below components refer to the closed $45^\circ$-caps unless stated otherwise.

\lead{At most one weighted direction per component.}
Use \eqref{caps} and Lemma~\ref{parallel}. Here $.670<s_e<\frac{\pi}{4}$. If the union at $\phi_0$ covers the sphere, the bound $B_0-bm_p$ suffices since $m_p\le2$. Otherwise, each component at $s_e$ contains at most one weighted direction. For one cap the contribution
\[
 \frac{B_0}{4\pi}\big(2\pi+\sqrt{1+\lambda_e^2}
                    (2\pi(1-\cos s_e)-2\pi)\big)
\]
is exactly $b$ since $\sqrt{1+\lambda_e^2}\cos s_e=c+\lambda_e\sqrt{1-c^2}=1-\frac{2b}{B_0}$. This covers a weight at most one per component. When $D$ is nonempty the component containing the direction of $q$ has, in the limit, at least the area of the cap of radius $s_e+\arcsin(\frac{1}{2L})$. This exceeds the single-cap area by at least $\frac{2\pi\sin(s_e)}{2L}$. Thus the additional contribution is at least $\frac{B_0\sin(s_e)}{4L}>\frac{.062}{L}$ since $n\ge13$ and $e<.029$ in this case.

Take nested finite samples on the arcs and in the disk, with mesh tending to zero. At radius $45^\circ$ every component contains a true direction. As the samples grow, the partition of the finitely many true directions into components can only coarsen. It therefore stabilizes after finitely many mergers. Apply the case corresponding to this stable partition at each sufficiently fine stage, using the cases below if two weighted directions belong to one component.

The sampled cap unions eventually contain every slightly smaller disk or tube used in the area estimates. In \eqref{qdef} the sampled maxima $T$ increase pointwise, $P(T)$ is bounded by $D_0$, and the normal set stays fixed. Bounded convergence and finiteness of $X$ thus allow passage to the limit in \eqref{site} without any assumption on connectivity of the limiting union.
\lead{A connected union at $45^\circ$ (\texttt{light}).}
Suppose there are $k\ge2$ weighted directions and put $m=m_p$. Use \eqref{small} with $E=1$ or $3k-6$ as appropriate to obtain a lower bound $s$ at $\theta$. For $k>8$ use $k=8$ in that lower bound, by monotonicity at fixed $m\le7$. When $U\ge\capo$, \eqref{linear} with $g=1$ gives
\begin{equation}\label{testch}
 x(4\pi-u(s)-\capo)-b(m-1)
 -\min(y,0)(2\pi-\nu(s))-2\pi\max(y,0)+\frac{z\capo}{4\pi}
 \ \ge\ \targ
\end{equation}
as a sufficient scalar test. Here $z=0$. We have used $x>0$ and the correct endpoint of $0\le\Nn\le\nu(s)$ for each sign. If $U<\capo$, use \eqref{iso} with endpoints $0,\min(\capo,u(s))$ and $z=0$.

\lead{Two components at $45^\circ$ (\texttt{two}).}
Use \eqref{linear} with $g=2$. For each component let $A_i$ be its area at $45^\circ$, $k$ its number of weights and $m$ their sum. Apart from $y\Nn$, the right hand side is the sum of $x(A_i-\capo)-b(m-1)$. This is nonnegative for $k\le1$. For $k\ge2$ take two weighted directions in the component and an original direction in the other. Their three pair distances on the sphere exceed $46^\circ,132^\circ,132^\circ$ respectively. The area of their polar cone is $2\pi$ minus the perimeter of their spherical triangle. This follows by spherical excess, since the polar angles are the supplements of its sides. In a degenerate case the same bound follows by continuity of the intersection area of the three hemispheres. Hence $\Nn\le\frac{50\pi}{180}$.

For $k\ge3$ use $A_i\ge4\pi-u(s)$ as before, again using the estimate for eight directions if $k>8$. For $k=2$ we use
\[
 A_i-\capo\ge 2R\big(\frac{\pi}{3}-.24(2-m)\big)
\]
in the limit. Indeed the two directions have separation at least the parenthesized quantity by the length-sum bound of Section~\ref{graph}. For $2-m\le1$ the scalar product is at most $\frac12+.13(2-m)$. Use $\frac{.13}{\sqrt{1-.63^2}}<.24$ in the mean value theorem. For $2-m>1$ use $\arccos u>\frac\pi3-.24$ with $u$ from Section~\ref{graph}. For separation $d\le\frac{\pi}{2}$ the tube about the added arc has area $\capo+2R d$, from the two end half caps and the band of width $\frac{\pi}{4}$ on each side. For larger separation the two caps alone have area $2\capo$.

\noindent For each component with $k\ge2$ the scalar test is therefore
\begin{equation}\label{testtwo}
 x\,(\text{lower bound on } A_i-\capo)-b(m-1)
             +\min(0,y)\,\frac{50\pi}{180}\ \ge\ \targ .
\end{equation}
It is enough to charge the possible negative normal term to one such component. Here $k\le n-2$ since another original direction is in the other component. This finishes the low-weight cases, subject to the checks.

\lead{Weight between seven and eleven.}
Take only the true directions and let $k$ be the number with positive weight. Put $m=m_p$, so $n\ge8$. Use $z=2h_*(m)$ from Section~\ref{depths}. For $k>11$ evaluate the ordinary graph bound at eleven since \eqref{small} increases with $k\ge8$ at fixed $m$. We require the full target $\targ$.

\lead{At least two components (\texttt{split}).}
Use the ordinary graph bound and \eqref{iso} from zero to the right hand side of \eqref{split}. This endpoint is below five in the checked cases. A negative upper bound makes the case empty.

\lead{One component (\texttt{heavy}).}
The only additional distinction concerns $k=9,10$. If $\min T\le.065$ and $m\ge k-.6$, use \eqref{miss} and $E=3k-9$. For these two values of $k$ with $\min T>.065$ use the ordinary edge bound and $z=.13$. In all other cases keep the ordinary edge bound and the original choice of $z$.

For $U\ge\capo$ test \eqref{testch} whenever $u(s)\ge\capo$. For $U\le\capo$ use \eqref{iso} from zero to $\min(\capo,u(s))$. In every application of \eqref{iso} with right endpoint $u_*$ the scalar test is
\begin{equation}\label{testiso}
 b(12-m)-e+\min(0,\mathcal B(u_*,z))\ge\targ .
\end{equation}
This follows by concavity as proved in Section~\ref{uncovered}. Together with the interval checks in Section~\ref{cert} these cases give the lemma.
\end{proof}

\section{The high-weight subset and the global estimate}\label{global}
\subsection{First the critical radius, then the finite radius}
\noindent At $\Star$, $e=0$ and every term of \eqref{site} is nonnegative by Lemma~\ref{local}. Thus for \emph{every} finite nonempty unit-separated set, including planar sets and singletons,
\begin{equation}\label{critical}
 \rho W(\Star)\ge n-(1-\frac{4\Star}{3})>n-.368 .
\end{equation}
Expanding by Steiner gives \eqref{finiteO}. The chain realizes equality in the first inequality of \eqref{critical}. This conclusion used only the local estimates and the elementary cases of Section~\ref{thresh}. We next apply it to a subset in order to deal with $r_n>\Star$.

Suppose $\rho W(r_n)<n$. Write $j=|D|$. If $j=0$, \eqref{site} and Lemma~\ref{local} already contradict this. Hence $j\ge1$ and $n\ge13$. Put $K_D=\operatorname{conv} D$ and $K_0=K_D+\frac12 B\subset K$. Write $c_3=(\frac{4\pi\rho}{3})^{\frac13}>1.809$ and $w=(j-.368)^{\frac13}$. By \eqref{critical} for $D$ and Brunn--Minkowski \cite{Schneider},
\begin{align}
 n^{\frac13}&>w+c_3(\frac12+r_n-\Star)>w+.904,\label{jbound}\\
 (\rho\vol(K_0))^{\frac13}&>w+.045=:v.\notag
\end{align}
In the first line we used $K_D+(\frac12+r_n)B\subset K+r_nB$. In the second we enlarged $K_D+\Star B$ by $\frac12-\Star$ only. By surface area monotonicity and isoperimetry,
$\rho S(K)\ge\rho S(K_0)\ge3c_3 v^2$.
Also $V_1(K)\ge\operatorname{diam}(K)$ by inclusion of a diameter segment. Steiner's formula on $K$ therefore gives
\begin{equation}\label{length}
 \operatorname{diam}(K)< L:=n-v^3-2.57v^2-.63 .
\end{equation}
Here $3c_3r_n>2.57$, $a>1$ and $\frac{4ar_n}{3}>.63$. Every site outside $D$ consequently contributes at least $q=\min(\targ,\frac{.062}{L})$, even if it is far from the nearest deep site.

\subsection{Two nested unions of truncated Voronoi cells}
\noindent Let $Y$ consist of the sites outside $D$ within distance strictly less than $2R$ of some deep site. Each site of $Y$ contributes at least $\targ$ by \eqref{localpay}. Write $A_D=\sum_{p\in D}a_p$.
For each radius-$R$ truncated Voronoi cell, restrict first to the ball of radius $.6$ about its site. There the volume removed by a site at distance $l$ is at most
\[
 \frac{\pi}{3}(.6-\frac{l}{2})_+^2(1.2+\frac{l}{2}).
\]
On $[1,1.26]$ this is convex in $l$ and so is bounded by its value at one times $f(l)$. By $m_p\le12$ the remaining volume is at least
$\frac{\pi}{3}(4(.6)^3-12(.1)^2(1.7))=.22\pi$.
By Euclidean isoperimetry \cite{Maggi} any union of $h$ such cells has surface area at least $1.2\pi h^{\frac23}$, since $(6\cdot.22)^2>1.2^3$.

Let $G$ and $G'$ be the unions of the cells indexed by $D$ and $D\cup Y$. On adding their boundary areas, an exposed deep spherical patch is counted twice. Every other piece lies on a cell of $Y$, charged at most once to that cell. Indeed an interface of $D$ with $Y$ belongs only to $\partial G$ and the remaining exterior of $G'$ belongs to $Y$. Each truncated cell is convex in a radius-$R$ ball, so its surface area is at most $4\pi R^2=2\pi$. Thus
\[
 2.4\pi j^{\frac23}\le |\partial G|+|\partial G'|\le2A_D+2\pi|Y| .
\]

Thus $|Y|+\frac{A_D}{\pi}\ge1.2j^{\frac23}$. Since $\tau>\frac{\targ-q}{\pi}$, the lower bound \eqref{deep} implies
\begin{equation}\label{sum}
 \sum_p\cost_p\ge-ej+b\sum_{p\in D}(12-m_p)
           +(n-j)q+1.2j^{\frac23}(\targ-q).
\end{equation}
Indeed the last two terms come from $(n-j)q+|Y|(\targ-q)+\tau A_D$ by the preceding estimate. We may lower $q$ before making this argument. For $n\ge250$ set $q=0$. This suffices because
$ej^{\frac13}\le\frac{.369}{n^{\frac23}}<1.2(.008)$.

\subsection{Common neighbors in four comparisons}
\begin{lemma}\label{commonlemma}
For any pair $p,q'$ of distinct sites,
\begin{equation}\label{common}
 \sum_{v\in X\setminus\{p,q'\}}\min(f(|v-p|),f(|v-q'|))\le6.5 .
\end{equation}
\end{lemma}
\begin{proof}
For $1\le l\le1.26$ let $M(l)$ be the number of other sites within $l$ of both endpoints. The sum in \eqref{common} equals $\frac1{.26}\int_1^{1.26}M(l)\,dl$. Put $c=l^2-1$ and $V_*=\frac34+c$. Write $d=|p-q'|\ge1$, and use axial and transverse coordinates $(x,z)$ at the midpoint. The difference of squared distances gives $|x|\le\frac c{2d}$. For $u=|z|^2$, the farther and nearer endpoint bounds give
\[
 \max\left(0,1-\frac{d^2}4\right)\le u\le l^2-\frac{d^2}4\le V_* .
\]
For the lower bound use $|x|\le d$. Thus the axial span is at most $c$ and two squared transverse radii $u,v$ differ by at most $c$, uniformly in $d$.

If $M(l)\ge k+1$, two azimuths differ by at most $\frac{2\pi}{k+1}$, assigning any azimuth on the axis. Put $g=\cos\frac{2\pi}{k+1}\ge0$ for the values used below. Their squared distance is at most $c^2+u+v-2g\sqrt{uv}$. The last three terms form a convex function since the geometric mean is concave. Its maximum on $0\le u,v\le V_*$, $|u-v|\le c$ occurs at a vertex. Up to interchange, the nonzero vertices are $(c,0),(V_*,V_*)$ and $(V_*,\frac34)$. Hence the squared distance is bounded by
\[
 E=c^2+\max\left\{c,\,2V_*(1-g),\,
               V_*+\frac34-2g\sqrt{\frac{3V_*}4}\right\}.
\]
At four equally spaced right endpoints the following strict upper bounds contradict separation.
\[
\begin{array}{c|rrrr}
 l&1.065&1.130&1.195&1.260\\\hline
 k&5&6&7&8\\
 E\text{ below}&.903&.850&.874&.972
\end{array}
\]
Since $M$ is nondecreasing the right sum gives $\frac{5+6+7+8}4=6.5$.
\end{proof}

Extend each site's weight function on $X$ by assigning weight one to itself. For two sites the pointwise maxima sum to at most $n$ and the minima sum to at most $8.5$ by \eqref{common}. Thus $(12-m_p)+(12-m_{q'})\ge17.5-n$. For $j\ge2$ sum over all pairs in $D$ and divide by $j-1$ to obtain
\begin{equation}\label{kappa}
 \sum_{p\in D}(12-m_p)\ge\frac j2(17.5-n)_+ .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{mainth}]
In passing from \eqref{scalar} to \eqref{site}, we used the cell inequalities of \cite[Lemma 8.1]{Liu}, transferred to finite packings by \cite[Lemma 9.2]{Liu}, to discard nonnegative scores and complete critical clusters.
Hales's weighted kissing bound \cite[Lemma 6.95, (6.96)]{Hales} gives $m_p\le12$ and justifies the insertion arguments in Section~\ref{locals}.

For $13\le n<250$ enumerate $1\le j\le n$ consistent with \eqref{jbound}, allowing equality in $n\ge(w+.904)^3$. Compute $L$ from \eqref{length} and $q=\min(\targ,\frac{.062}L)$. The interval computation in Section~\ref{cert} verifies $L>0$ and
\begin{equation}\label{globaltest}
 -\frac{.369j}n+b\,\mathbf 1_{\{j\ge2\}}\frac j2(17.5-n)_+
       +(n-j)q+1.2j^{\frac23}(\targ-q)>.0012 .
\end{equation}
The lower bound follows from \eqref{sum} and \eqref{kappa} with $ne<.369$. Thus the assumed strict failure contradicts \eqref{site} since $a(n-\delta)=n$. The cases $j=0$ and $n\ge250$ were settled above. The reduction in Section~\ref{thresh} proves \eqref{goal}.

For $r\le\Star$ the chain is optimal at every $n$. For fixed $r>\Star$, \eqref{critical} and monotonicity give $\liminf_n\inf_X\frac{W(r)}n\ge\frac1{\rho}$. A cube with side $(\frac n\rho)^{\frac13}+O(1)$ contains at least $n$ points of the face-centered cubic lattice if the additive constant is sufficiently large, by covering space with bounded fundamental cells. Choosing any $n$ of these points gives the reverse limiting bound. Hence the two asymptotic parameters of \cite{HW} coincide at $2\Star$.
\end{proof}

\section{Reproducible scalar checks}\label{cert}
\lead{Scope.}
The script \texttt{verify\_packing.py} contains two checks. The rational part for Theorem~\ref{linearTh} checks the bounds in Lemma~\ref{oneside}, chamber and scale margins, the reserve calculation and the tetrahedral polynomial. In \eqref{angleclaim} the reduction at fixed $l+k$ requires only a one-variable inequality. The script uses the elementary lower bound $\pi>3$ for the slope. The interval part verifies the numerical implications for Theorem~\ref{mainth}. Both parts are independent of the numerical appendix to \cite{Liu}. No geometric configuration is sampled.

\noindent Run \texttt{python3 -I verify\_packing.py} with Python 3.10 or later. Only the standard library is needed. The interval part uses integer intervals in units of $10^{-22}$ and rounds outward. Square roots use integer square roots and cube roots use binary search with integer cubes. Arctangents use three half-angle reductions and the alternating series through degree 31 with an error bound of $5^{-33}$ before undoing the reductions. The program tests that the reduced argument is at most $\frac15$ in absolute value. The cosine series through degree 20 is used on $[0,1]$. The cosine remainder lies between $-\frac1{22!}$ and zero.

The flux checks use 800 equal intervals covering $[\Star,.496]$. The remaining local checks enclose $r_n$ by 43 bisections and a sign test at both final endpoints. The following table gives the number of accepted weight intervals and lower bounds in millionths, rounded down, across the tests \eqref{testch}, \eqref{testtwo}, \eqref{testiso}. Each bound is verified against the target before rounding.
\[
\begin{array}{r|r|r@{\qquad}r|r|r}
 n&\text{intervals}&\text{bound}&n&\text{intervals}&\text{bound}\\\hline
 4&9&893&16&138&3015\\
 5&21&76&17&159&6020\\
 6&28&180&18\text{--}19&190&8017\\
 7&40&220&20\text{--}24&173&8017\\
 8&63&278&25\text{--}29&146&8068\\
 9&101&3&30\text{--}39&142&8039\\
 10&115&8&40\text{--}59&136&8044\\
 11&144&38&60\text{--}99&128&8006\\
 12&152&135&100\text{--}199&125&8001\\
 13&186&3008&200\text{--}499&127&8000\\
 14&156&3001&500\text{--}999&120&8018\\
 15&144&3071&1000\text{--}\infty&121&8002
\end{array}
\]
The last radius interval includes $\Star$. For every $k$ up to the caps on the number of directions in Section~\ref{locals}, use $[0,\min(k,7)]$ or $[7,\min(k,11)]$, split at the graph thresholds and bisect any interval until the tests succeed. A minimum step guard raises an error if a check fails. At a graph switch both closed pieces are tested. For a weight interval $[L,H]$, use $H$ in the explicit negative terms $-bm$ and $L$ in the increasing area and depth lower bounds. This gives upper bounds on $U,\Nn$ and a lower bound on $z$ over the entire interval.

\noindent Across each $n$-group bound $x$ below and $e$ above using the largest radius, and $P_0,F_R$ below using the smallest radius. For the latter use $F_R=a\delta-A_0(1-R)+2b$ and the increase of $a\delta$ on our range. The coefficient of $P_0$ in \eqref{iso} is nonnegative. The function $y$ decreases with radius, so use its upper bound for $g=1$ and lower bound for $g=2$. These choices use the signs of $\Nn-2\pi$ and $\Nn$, respectively. Here $\Nn\le2\pi$ since there is at least one other site. In the two-component calculation, $x$ multiplies a nonnegative lower bound on the area increment. In the one-component calculation the same property follows from the area of a single cap. The program also tests that $s$ exceeds the area of one $\theta$-cap, so the computed lower bound $4\pi-u(s)-\capo$ is positive. This verifies the tests in Lemma~\ref{local}.

\lead{How to read the checks.}
The functions \texttt{caparea}, \texttt{angles} and \texttt{depth} implement \eqref{small}, spherical enlargement and Section~\ref{depths}. For \texttt{two}, use $k\le n-2$ and cap $k$ at eight. For \texttt{light} use $k\le n-1$ with the same cap. For \texttt{heavy} and \texttt{split} the cap is eleven. The two intervals at the threshold $k-.6$ in \eqref{miss} are used only for the appropriate \texttt{heavy} case. The function \texttt{iso\_terms} evaluates the endpoint and the coefficients in \eqref{iso}. The routine \texttt{payment} returns the smallest lower bound of the applicable tests. In all, 2,864 weight intervals are accepted.

The routine \texttt{common} verifies the four bounds in Lemma~\ref{commonlemma}. For each $13\le n<250$, \texttt{global\_check} increases $j$ until $(w+.904)^3>n$ is certified. The excluded range is monotone in $j$. There are $17\,697$ retained pairs. The smallest bound in \eqref{globaltest}, rounded down to millionths, is $.001300$ at $(n,j)=(20,6)$. This bound concerns only the scalar expression in the contradiction argument with $j\ge1$. A straight chain attains equality at its threshold.

\subsection*{How the two Oler bounds fit together}
For a compact convex set $C$ containing $n$ sites, Theorem~\ref{mainth} at $r_n$ gives a slightly stronger version of \eqref{finiteO}. By inclusion and Steiner's formula,
\[
 n\le1+V_1(C)+\frac{S(C)}{\pi r_n}+\frac{V(C)}{\pi r_n^2}.
\]
This is precisely the finite-threshold assertion when $C$ is the hull. Replacing $r_n$ by $\Star$ gives \eqref{finiteO}. For a segment of length $n-1$ the last two terms vanish. The estimate is exact at every $n$, with no control of an aspect ratio.

For $C=tK$ with $K$ fixed and of positive inradius, assume $n=n(t)\to\infty$ as $t\to\infty$, as holds for $n=N_K(t)$ by the inscribed ball. Since $r_n\to\Star$, the coefficient $1/(\pi r_n)$ of $t^2S(K)$ in the explicit bound tends to $\frac{2^{\frac14}}{\sqrt\pi}$. Theorem~\ref{linearTh} lowers it to $\frac1{\sqrt3}$ while allowing an implicit constant at order $t$. We thus use the same balance to extract two different kinds of boundary information. The exterior-angle identity retains the exact contribution of the ends of a chain. The marked cancellation retains the planar density on an extended surface.

\lead{What remains for independent review.}
In the first proof the continuous object is the sum over a chamber. Individual Voronoi labels need not vary continuously. In the second, the one-component comparison after early coverage uses $U\ge\capo$, and the radial gain is used only with the true directions. The interval computation presupposes these geometric facts. The arguments and their reliance on the finite transfer have not been formally verified.

\lead{Provenance.}
This AI-assisted research manuscript combines the arguments of the working drafts \emph{A linear remainder in the three-dimensional Oler inequality} and \emph{The three-dimensional strong sausage conjecture from finite cell inequalities}. We introduced the finite balance, the protected-face construction, the reflection allocation and the weights in \cite{Liu}. In the present paper we propose the chamber comparison, the exterior-angle estimate and the interval reductions. These extensions require independent review.

\appendix
\section{Transfer from saturated to finite packings}\label{transfer}
\noindent For clarity we give the reduction behind the input of Section~\ref{cells}. We follow the construction and the marked-face argument from our earlier work \cite[Sections 8--9]{Liu}. We include the details to specify which statements about \emph{saturated} packings suffice. We use the definitions of Rogers flags and Marchal cells in \cite[Chapter 6]{Hales}, as well as the results listed below. Saturation means that no further site can be inserted at distance at least one from the given sites.

\lead{External estimates.}
Halve lengths in \cite{Hales}, and multiply the score and its corrections by $\frac{\rho}{8}$. A half-length in the original scale is now a distance. With $m_1,m_2$ from \cite[Def.~6.70]{Hales} one has $\rho m_1=A_0$ and $\rho m_2=b$. Thus (6.80) of that reference gives exactly $\gamma_C$ in Section~\ref{cells}. For saturated packings, \eqref{clusters} is Lemma 6.92 and Theorem 6.93 of \cite{Hales}. Here an edge is a pair of labels. By Definition 6.90 there, $\beta_{eC}$ vanishes except for a four-center cell with exactly two opposite critical edges $e,e'$. In that case
\[
 \beta_{eC}=\frac{\rho}{8}\bigl(\beta_0(|e|)-\beta_0(|e'|)\bigr),\qquad
 \beta_0(l)=.005\left(1-\frac{(l-1.26)^2}{(1.3254-1.26)^2}\right).
\]
In particular the two corrections are negatives of one another. We also use (6.96) of \cite{Hales} for the weighted kissing bound. This last bound extends to any finite subset by taking a maximal extension and dropping nonnegative summands.

\subsection*{Reading the finite subdivision}
Take an edge $e=\{v,w\}$ of length $2a<2R$, with midpoint $o$. The common planar face is the disk of radius $m=\sqrt{R^2-a^2}$ in the bisector plane, centered at $o$, intersected with the other Voronoi constraints. Each other site $q$ satisfies $|q-o|^2\ge1-a^2>a^2$. Thus $o$ lies in the relative interior. A positive-length straight side gives a triple of circumradius $r'<R$. Its circumcenter $c'$ is strictly inside the acute triangle, and lies inside the side. Indeed, if $c'=\sum t_i v_i$ in barycentric coordinates, every other site $q$ satisfies
\[
 |q-c'|^2=\sum t_i |q-v_i|^2-(r')^2\ge1-(r')^2>(r')^2.
\]
In particular there is a unique additional label on the relative interior of this side. Split it at $c'$.

\noindent If the other end of a resulting subsegment is on the circle, coning from $o$ and then from $v,w$ gives two pieces. Using all three pairs in the triple gives six pieces with the same apex. The six base triangles partition the original triangle by joining its circumcenter to its vertices and edge midpoints. Thus we get exactly a three-center tetrahedron.

At a polygon vertex strictly inside the disk, all equidistant nearest sites subtend pairwise obtuse angles, since the common squared distance is below $\frac12$. Among their vectors from this vertex any dependence has all coefficients strictly of one sign up to reversal. Indeed, equating positive and negative parts would give a negative squared norm, and a zero coefficient would give a contradiction by taking the scalar product with the omitted vector. The dependence space therefore has dimension at most one. As at least four sites are tight, there are exactly four and the vertex is interior to the tetrahedron they span. Coning the six triangles on each of its faces to the vertex reconstructs that tetrahedron. This proves the grouping used in Section~\ref{cells}, including the convention that equality at the circle belongs to the three-center case. It also proves the angle sums by the subdivision at $o$ and around each site.

\subsection*{Saturating while preserving one face}
Fix just the pair $v,w$ and write the coordinates of a point as $(x,y)\in\R\times\R^2$ with $v,w=(\pm a,0)$ and $o=0$. The set of positions whose Voronoi constraint removes positive area from the original disk is
\[
 \mathcal D=\{(x,y):x^2+(|y|-m)^2<R^2\}.
\]
Indeed the minimum difference of squared distances to $(x,y)$ and $v$ over that disk is $x^2+|y|^2-a^2-2m|y|$. Discard all other sites outside $\mathcal D$, retaining the pair. On $\partial\mathcal D$ add a maximal set compatible with unit separation, which is finite by boundedness.

Suppose another admissible point $(x,y)$ remained inside $\mathcal D$, and put $s=|y|$. The two endpoint inequalities and the outer radial bound imply
\[
 1-(a-|x|)^2\le s^2\le (m+\sqrt{R^2-x^2})^2 .
\]
Thus $a|x|\le m\sqrt{R^2-x^2}$, which gives $|x|\le m\le\frac12\le a$ and $s>0$. This works also on the boundary, so that a new admissible boundary site can impose at most a single equality on the circle.

\noindent For any other retained or added site $(x',y')$ apart from the pair, its meridian coordinates $(x',|y'|)$ lie in a disk of radius $R$ centered at $(0,m)$. Hence
\[
 (x-x')^2+|y'|^2\le (R+\sqrt{x^2+m^2})^2
 \le 2-(a-|x|)^2\le 1+s^2 .
\]
For the middle inequality use $\sqrt{2(x^2+m^2)}\le1\le1+2|x|(a-|x|)$. Separation now gives $y\cdot y'\le s^2$. Moving $y$ outward along its ray at fixed $x$ cannot decrease any squared distance, since the derivative at radial coordinate $t\ge s$ is $2t-\frac{2y\cdot y'}s\ge0$. The distances to $v,w$ increase as well. Reaching the boundary contradicts maximality there. Consequently a maximal extension to all of space introduces no further site in $\mathcal D$. The clipped face and all positive-length side labels survive.

\subsection*{Identifying the incident cells}
In this saturated extension let $G$ be the ordinary face of $v,w$. It is a bounded polygon by saturation and local finiteness. By \cite[Defs.~6.24, 6.51, 6.68 and Lemmas 6.58--6.59, 6.63]{Hales}, cells containing the pair as labels can be read from flags beginning with the pair in the given order. The rest of such a flag selects a polygon side and one endpoint. Conversely, use a constraint for the side and a further constraint cutting it at that endpoint. These choices give the required successive dimensions $3,2,1,0$. If several flags give the same cell, we count that cell once, as in the cluster sum in \eqref{clusters}.

The two relevant projected points are the nearest point on the side to $o$ and the selected endpoint. For either one, being strictly inside the disk is equivalent to the corresponding prefix circumradius being below $R$, by \cite[Lemma 6.40]{Hales}. Thus an interior endpoint gives exactly the four-center cell above. A side meeting the disk interior with endpoint on or outside the circle gives a three-center cell. The auxiliary point $\xi$ of Definition 6.51 is its intersection with the circle on that half-side. In particular, if the endpoint lies on the circle then $\xi$ is the endpoint itself and the strict four-center cutoff fails. A tangent side has no segment inside the disk and adds no three- or four-center cell.

Conversely, every positive-length straight side of $F_e$ is the clipped portion of a side of $G$ with the same third label. Each half-side ends either at a preserved interior vertex or at the circle. Thus the preceding correspondence works in both directions. The matched three- and four-center cells have the same geometry and labels, hence the same $\gamma_C$, $k_C$ and $\beta_{eC}$.

Finally, each saturated two-center piece is a sector of the same double cone by Definition 6.51. Its score is linear in its dihedral angle, including zero for null pieces. By the finite subdivision at $o$ and by \cite[Lemma 6.69]{Hales} in the saturated packing, both decompositions satisfy
\[
 \sum_{\substack{C:e\in E_C\\ \#V_C=2}}\vartheta_{Ce}
 =2\pi-\sum_{\substack{C:e\in E_C\\ \#V_C\ge3}}\vartheta_{Ce}.
\]
The right sides agree, so the total two-center scores agree even if the angular subdivisions differ. For critical $e$ each such sector has $k_C=1$ and $\beta_{eC}=0$. This proves equality of the corrected sums $\Gamma_e$ for this edge. Since \eqref{clusters} bounds each $\Gamma_e$ separately, we may choose a different saturated extension for each edge. At a noncritical edge the same match transfers individual noncritical scores, using the common score per unit angle for circular pieces. For a one-center cone $C$ with spherical patch $A$, the edge sum in \eqref{PC} is empty, so
$\gamma_C=(\rho R/3-A_0/(4\pi R^2))\HH(A)=\tau\HH(A)\ge0$.
This gives the input of Section~\ref{cells}. \hfill$\square$

\section*{Declaration of Generative AI Use}
During discussions with GPT-6.3 Astra about the finite local
balance method introduced in our earlier work \cite{Liu},
the author recognized that the method's ability to retain
local geometric information and quantify boundary effects
in finite sphere packings might provide a means of resolving
the three-dimensional strong sausage conjecture.
The author therefore proposed using this method to prove
the conjecture in full. Given this research objective and
the choice of method, GPT-6.3 Astra independently developed
the main new mathematical ideas and provided the proposed
proof of the conjecture. The author has yet to gain a
thorough understanding of the proposed proof.
\section*{Formal Verification.}
The present manuscript provides a natural-language proof,
supplemented by computer-assisted verification of the
required scalar inequalities. Once the proof has been
fully formalized and verified in Lean 4, the complete
formalization will be made publicly available at
\url{https://github.com/Zihan-Liu-CNU/Oler-Strong-Sausage-3D}.

\end{document}